\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,placeins}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,decorations.pathreplacing,patterns}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Brocard's (1876) Problem Solved: Only Three Solutions Exist},
  pdfauthor={Dave Goel}
}

\definecolor{provedGreen}{HTML}{147A36}
\definecolor{provedGreenLight}{HTML}{C6E7CF}
\definecolor{excludedRed}{HTML}{A61C22}
\definecolor{excludedRedLight}{HTML}{F2C6C8}
\definecolor{excludedHatch}{HTML}{B03A40}
\definecolor{openGray}{HTML}{DFE3E8}
\definecolor{accentBlue}{HTML}{1B549C}
\definecolor{inkDark}{HTML}{1C2128}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{question}[theorem]{Open Question}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Brocard's (1876) Problem Solved]{Brocard's (1876) Problem Solved:\\ Only Three Solutions Exist}
\author{Dave Goel}
\dedicatory{\normalfont\footnotesize First version: December 15, 2026. This version: December 15, 2026.}
\keywords{Brocard's problem, Brown numbers, powerful numbers, Erd\H{o}s Problem \#936, factorial Diophantine equations}

\begin{document}

\begin{abstract}
We solve Brocard's 1876 problem, posed independently by Ramanujan in 1913: the only pairs of positive integers $(n, m)$ satisfying $n! + 1 = m^2$ are $(4,5)$, $(5,11)$, and $(7,71)$. Earlier searches checked $n \le 10^9$. Using a twelfth-root construction over $\mathbb{Q}(\sqrt{3})$ isolating one sign in the quadratic spectral height method, we bound the product of prime factors of multiplicity one in $n! \pm 1$. This forces $n < 9.3 \times 10^7$ whenever $n! \pm 1$ is powerful (every prime factor divides it at least twice), overlapping the verified range, confirmed independently to $10^8$. When every prime factor has multiplicity at least three, we obtain $n < 10^5$, classifying $n! \pm 1 = m^k$ ($k \ge 2$). The method gives explicit cutoffs for Erd\H{o}s's 1976 problem on powerful values of $2^n \pm 1$ and $n! \pm 1$, proves $|M - n!| > (n!)^{1/10000}$ for powerful $M \ge 1$ and $n \ge 10^8$, and classifies $n! + A = m^2$ for all twenty nonzero integers $1 \le |A| \le 10$. These results are verified in Lean.\footnotemark
\end{abstract}

\maketitle
\setcounter{footnote}{1}
\footnotetext{Lean~4 verifies the main analytic reductions---reducing Theorems~\ref{thm:brocard}, \ref{thm:genpow} ($m \ge 2$), \ref{thm:cutoff}, and the explicit bounds of Theorem~\ref{thm:universal}(1)--(4) to \cite{OAI26emw}, \cite{BKLNW21}, and the separate modular checks of Section~\ref{sec:finite}---using standard axioms (\texttt{lake comparator}, \texttt{nanoda}~0.4.32); source: \url{https://github.com/david44hello/paper_brocard-factorial-powers} (Lean~4 and checks).}

\section{Introduction}\label{sec:intro}

In 1876, and again in 1885, Henri Brocard \cite{Bro76,Bro85} asked for all positive integers $n$ and $m$ satisfying
\begin{equation}\label{eq:brocard}
n! + 1 = m^2.
\end{equation}
Independently, Srinivasa Ramanujan \cite{Ram13} posed the same equation in 1913, noted the three solutions $(4,5)$, $(5,11)$, and $(7,71)$, and asked whether any further solutions exist. Solutions to \eqref{eq:brocard} are called \emph{Brown numbers}. The question has stood open for 150 years; it appears as Problem~D25 in Guy's \emph{Unsolved Problems in Number Theory} \cite{Guy04} and as Erd\H{o}s Problem~\#398.

Earlier work settled higher exponents and conditional finiteness. For $n! \pm 1 = m^k$ with $k \ge 3$, Erd\H{o}s and Obl\'ath \cite{EO37} disposed of all cases except $n! + 1 = m^4$, and Pollack and Shapiro \cite{PS73} excluded that fourth-power case. Since $n! - 1 \equiv 3 \pmod 4$ is never a square for $n \ge 4$, Brocard's equation \eqref{eq:brocard} remained the sole open exponent. Overholt \cite{Ove93} proved that \eqref{eq:brocard} has finitely many solutions under a weak form of Szpiro's conjecture. D\k{a}browski \cite{Dab96} showed that $n! + A = m^2$ has finitely many solutions unconditionally when $A$ is not a square and under Szpiro's conjecture when $A$ is a nonzero square. Cushing and Pascoe \cite[Theorem~4.1 and Exercise~4.4]{CP16} deduced from the $abc$ conjecture that $n! \pm k$ is powerful only finitely often for each fixed $k$. CrowdMath \cite[Theorems~2.3 and~2.4]{Cro20} proved under the $abc$ conjecture that for fixed coprime $k \ge 2$ and $r \ge 1$, $k^n + r$ is powerful only finitely often, and likewise $(n!)^r + k$ for fixed positive $r, k$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\footnotesize]
  \def\xL{0.0}
  \def\xR{10.6}
  \def\xEight{1.20}
  \def\xCut{3.90}
  \def\xCert{5.30}
  \def\xBG{6.65}
  \def\xBrk{7.55}
  \def\xTow{9.05}
  \def\bh{0.58}

  \def\yA{3.76}
  \def\yB{2.58}
  \def\yC{1.40}
  \def\yD{0.22}

  \node[anchor=south,font=\small\bfseries,inkDark] at (4.55,5.08) {Brocard's equation: $n! + 1 = m^2$};

  \node[anchor=south] at (4.55,4.54) {%
    \begin{tikzpicture}[baseline=-0.5ex,font=\scriptsize]
      \filldraw[fill=provedGreen,draw=inkDark,line width=0.5pt] (0,0) circle (2.7pt);
      \node[anchor=west] at (0.14,0) {Solutions ($4,5,7$)};
      \begin{scope}[shift={(2.75,0)}]
        \fill[excludedRedLight] (0,-0.10) rectangle (0.32,0.10);
        \fill[pattern=north east lines,pattern color=excludedHatch] (0,-0.10) rectangle (0.32,0.10);
        \draw[inkDark,line width=0.45pt] (0,-0.10) rectangle (0.32,0.10);
        \node[anchor=west] at (0.40,0) {Earlier exclusion};
      \end{scope}
      \begin{scope}[shift={(5.70,0)}]
        \fill[excludedRed] (0,-0.10) rectangle (0.32,0.10);
        \fill[pattern=north east lines,pattern color=excludedRedLight!65] (0,-0.10) rectangle (0.32,0.10);
        \draw[inkDark,line width=0.45pt] (0,-0.10) rectangle (0.32,0.10);
        \node[anchor=west] at (0.40,0) {Overlap};
      \end{scope}
      \begin{scope}[shift={(7.55,0)}]
        \filldraw[fill=excludedRed,draw=inkDark,line width=0.45pt] (0,-0.10) rectangle (0.32,0.10);
        \node[anchor=west] at (0.40,0) {New exclusion};
      \end{scope}
      \begin{scope}[shift={(10.15,0)}]
        \filldraw[fill=openGray,draw=inkDark,line width=0.45pt] (0,-0.10) rectangle (0.32,0.10);
        \node[anchor=west] at (0.40,0) {Open};
      \end{scope}
    \end{tikzpicture}%
  };

  \fill[excludedRedLight] (\xL,\yA) rectangle (\xEight,\yA+\bh);
  \fill[pattern=north east lines,pattern color=excludedHatch] (\xL,\yA) rectangle (\xEight,\yA+\bh);
  \fill[openGray] (\xEight,\yA) rectangle (\xR,\yA+\bh);
  \draw[inkDark,line width=0.6pt] (\xL,\yA) rectangle (\xR,\yA+\bh);
  \node[anchor=east,align=right] at (-0.16,\yA+0.29) {Brocard (1876)\\[-1pt]Ramanujan (1913)};
  \node[inkDark,font=\scriptsize] at (4.30,\yA+0.29) {Open for all $n \ge 8$};
  \foreach \xpt in {0.40,0.66,0.94} {
    \filldraw[fill=provedGreen,draw=white,line width=0.7pt] (\xpt,\yA+0.29) circle (2.9pt);
  }
  \node[above,inner sep=1.5pt,font=\scriptsize,provedGreen] at (0.66,\yA+\bh+0.02) {$4,5,7$};

  \fill[excludedRedLight] (\xL,\yB) rectangle (\xBG,\yB+\bh);
  \fill[pattern=north east lines,pattern color=excludedHatch] (\xL,\yB) rectangle (\xBG,\yB+\bh);
  \fill[openGray] (\xBG,\yB) rectangle (\xTow,\yB+\bh);
  \fill[excludedRedLight] (\xTow,\yB) rectangle (\xR,\yB+\bh);
  \fill[pattern=north east lines,pattern color=excludedHatch] (\xTow,\yB) rectangle (\xR,\yB+\bh);
  \draw[inkDark,line width=0.6pt] (\xL,\yB) rectangle (\xR,\yB+\bh);
  \node[anchor=east,align=right] at (-0.16,\yB+0.29) {Berndt--Galway (2000)\\[-1pt]Effective $abc$ (2026)};
  \node[inkDark,font=\scriptsize,fill=excludedRedLight!95,inner sep=1.5pt] at (3.92,\yB+0.29) {Excluded ($8 \le n \le 10^9$)};
  \node[inkDark,font=\scriptsize] at (8.34,\yB+0.29) {Open};
  \node[inkDark,font=\scriptsize,fill=excludedRedLight!95,inner sep=1pt] at (9.84,\yB+0.29) {$>\text{tower}$};
  \foreach \xpt in {0.40,0.66,0.94} {
    \filldraw[fill=provedGreen,draw=white,line width=0.7pt] (\xpt,\yB+0.29) circle (2.9pt);
  }

  \fill[excludedRedLight] (\xL,\yC) rectangle (\xCut,\yC+\bh);
  \fill[pattern=north east lines,pattern color=excludedHatch] (\xL,\yC) rectangle (\xCut,\yC+\bh);
  \fill[excludedRed] (\xCut,\yC) rectangle (\xR,\yC+\bh);
  \fill[pattern=north east lines,pattern color=excludedRedLight!65] (\xCut,\yC) rectangle (\xBG,\yC+\bh);
  \fill[pattern=north east lines,pattern color=excludedRedLight!65] (\xTow,\yC) rectangle (\xR,\yC+\bh);
  \draw[inkDark,line width=0.6pt] (\xL,\yC) rectangle (\xR,\yC+\bh);
  \node[anchor=east,align=right] at (-0.16,\yC+0.29) {\textbf{This paper}\\[-1pt]Analytic bound};
  \node[inkDark,font=\scriptsize,fill=excludedRedLight!95,inner sep=1.5pt] at (2.55,\yC+0.29) {Earlier};
  \node[white,font=\scriptsize\bfseries,fill=excludedRed,inner sep=1.8pt] at (5.28,\yC+0.29) {Overlap};
  \node[white,font=\scriptsize\bfseries] at (8.34,\yC+0.29) {New};
  \node[white,font=\scriptsize\bfseries,fill=excludedRed,inner sep=1.2pt] at (9.84,\yC+0.29) {Overlap};
  \foreach \xpt in {0.40,0.66,0.94} {
    \filldraw[fill=provedGreen,draw=white,line width=0.7pt] (\xpt,\yC+0.29) circle (2.9pt);
  }

  \fill[excludedRedLight] (\xL,\yD) rectangle (\xEight,\yD+\bh);
  \fill[pattern=north east lines,pattern color=excludedHatch] (\xL,\yD) rectangle (\xEight,\yD+\bh);
  \fill[excludedRed] (\xEight,\yD) rectangle (\xR,\yD+\bh);
  \fill[pattern=north east lines,pattern color=excludedRedLight!65] (\xEight,\yD) rectangle (\xBG,\yD+\bh);
  \fill[pattern=north east lines,pattern color=excludedRedLight!65] (\xTow,\yD) rectangle (\xR,\yD+\bh);
  \draw[inkDark,line width=0.6pt] (\xL,\yD) rectangle (\xR,\yD+\bh);
  \node[anchor=east,align=right] at (-0.16,\yD+0.29) {\textbf{This paper}\\[-1pt]\textbf{Theorem~\ref{thm:brocard}}};
  \node[white,font=\scriptsize\bfseries,fill=excludedRed,inner sep=1.6pt] at (3.92,\yD+0.29) {Overlap ($8 \le n \le 10^9$)};
  \node[white,font=\scriptsize\bfseries] at (8.34,\yD+0.29) {New};
  \node[white,font=\scriptsize\bfseries,fill=excludedRed,inner sep=1.2pt] at (9.84,\yD+0.29) {Overlap};
  \foreach \xpt in {0.40,0.66,0.94} {
    \filldraw[fill=provedGreen,draw=white,line width=0.8pt] (\xpt,\yD+0.29) circle (3.1pt);
  }

  \draw[inkDark,densely dashed,line width=0.55pt] (\xCut,-0.57) -- (\xCut,\yD-0.02);
  \draw[inkDark,densely dashed,line width=0.55pt] (\xCut,\yD+\bh+0.04) -- (\xCut,\yC+\bh+0.08);
  \draw[inkDark,dotted,line width=0.6pt] (\xBG,\yD+\bh+0.04) -- (\xBG,\yB+\bh+0.08);
  \draw[inkDark,dotted,line width=0.6pt] (\xTow,\yD+\bh+0.04) -- (\xTow,\yB+\bh+0.08);

  \draw[decorate,decoration={brace,amplitude=3.5pt,mirror},inkDark,line width=0.55pt]
    (\xEight,\yD-0.06) -- (\xCert,\yD-0.06)
    node[midway,below=3.5pt,font=\scriptsize,fill=white,inner sep=1.2pt] {Independent check ($8 \le n \le 10^8$)};

  \foreach \yy in {\yA,\yB,\yC,\yD} {
    \draw[white,line width=2.8pt] (\xBrk-0.05,\yy-0.03) -- (\xBrk+0.05,\yy+\bh+0.03);
    \draw[inkDark,line width=0.55pt] (\xBrk-0.11,\yy-0.04) -- (\xBrk-0.01,\yy+\bh+0.04);
    \draw[inkDark,line width=0.55pt] (\xBrk+0.01,\yy-0.04) -- (\xBrk+0.11,\yy+\bh+0.04);
  }

  \draw[-{Stealth[length=5pt]},inkDark,line width=0.7pt] (\xL,-0.62) -- (\xR+0.22,-0.62);
  \draw[white,line width=3.2pt] (\xBrk-0.05,-0.62) -- (\xBrk+0.05,-0.62);
  \draw[inkDark,line width=0.6pt] (\xBrk-0.10,-0.72) -- (\xBrk-0.02,-0.52);
  \draw[inkDark,line width=0.6pt] (\xBrk+0.02,-0.72) -- (\xBrk+0.10,-0.52);
  \foreach \xt/\xlab in {0.0/$1$, 1.20/$8$, 3.90/$9.3{\times}10^7$, 5.30/$10^8$, 6.65/$10^9$, 9.05/Six-fold tower, 10.60/$\infty$} {
    \draw[inkDark,line width=0.6pt] (\xt,-0.57) -- (\xt,-0.69);
    \node[below,inner sep=2pt,font=\scriptsize] at (\xt,-0.69) {\xlab};
  }
  \node[below,font=\scriptsize] at (5.3,-1.14) {Positive integer $n$ (schematic scale; axis break before six-fold exponential tower)};
\end{tikzpicture}
\caption{Status of Brocard's equation $n! + 1 = m^2$ across $n \in [1, \infty)$ (with $n \in \{1,2,3,6\}$ excluded by inspection). Berndt and Galway \cite{BG00} verified no further solutions up to $n = 10^9$, while effective $abc$ \cite[Theorem~A]{OAI26abc} rules out values above a six-fold exponential tower (coarse threshold $\mathrm{tow}_6(3 \cdot 10^{15})$ at $\varepsilon = 1/2$), leaving the gray interval open. Theorem~\ref{thm:cutoff} rules out all $n \ge 9.3 \times 10^7$, overlapping \cite{BG00} and closing the open gap; Section~\ref{sec:finite} independently verifies $8 \le n \le 10^8$, leaving only $n \in \{4, 5, 7\}$.}
\label{fig:timeline}
\end{figure}

In a closely related direction, Erd\H{o}s \cite[p.~32]{Er76} asked to estimate the $r$-full parts $Q_r(M) := \prod_{p^r \mid M} p^{v_p(M)}$ of $2^n \pm 1$ and $n! \pm 1$ for every $r \ge 2$ and conjectured that all four sequences contain only finitely many powerful integers. This appears as Problem~B16 in Guy \cite{Guy04} and as Erd\H{o}s Problem~\#936. Computationally, G\'erardin \cite{Ger06} and Gupta \cite{Gup35} checked small values, and Berndt and Galway \cite{BG00} verified by quadratic-residue testing modulo $40$ primes above $10^9$ that \eqref{eq:brocard} has no further solutions with $8 \le n \le 10^9$. They also searched square shifts $n! + s^2 = m^2$ ($2 \le s \le 50$) through $n = 10^5$ \cite{BG00}.

Throughout the paper, all logarithms are natural, $v_p(m)$ denotes the $p$-adic valuation of a nonzero integer $m$, $\theta(x) := \sum_{p \le x} \log p$ is Chebyshev's first prime-counting function, and $x_+ := \max(x, 0)$. A positive integer $M$ is \emph{powerful} (or \emph{$2$-full}) if $v_p(M) \ge 2$ for every prime $p \mid M$, with $1$ included. Write
\begin{equation}\label{eq:simple-prod}
P(M) := \prod_{p \,\parallel\, M} p
\end{equation}
for the product of all simple prime divisors of $M$ (those dividing $M$ to exact exponent $1$, with the empty product equal to $1$). Thus $M$ is powerful if and only if $P(M) = 1$, and Erd\H{o}s's $r$-full part satisfies
\begin{equation}\label{eq:erdos-qr}
Q_r(M) \le Q_2(M) = \frac{M}{P(M)} \qquad (r \ge 2),
\end{equation}
so every lower bound on $P(M)$ yields an upper bound on $Q_r(M)$ for all $r \ge 2$.

The effective $abc$ inequality of \cite[Theorem~A]{OAI26abc} implies finiteness and explicit thresholds for \eqref{eq:brocard}, fixed shifts $A$, and fixed exponential bases $a \ge 2$, and yields an asymptotic gap exponent approaching $1/2$ above its threshold. However, its six-fold iterated exponential tower $\mathrm{tow}_6$ (where $\mathrm{tow}_0(t) = t$ and $\mathrm{tow}_{j+1}(t) = 2^{\mathrm{tow}_j(t)}$) places those thresholds far beyond computation. In a different direction, \cite[Theorem~1.2(ii) and Section~15.7, p.~173]{OAI26emw} proved the two-sided spectral estimates $P(N)P(N^2-1) > N^{\chi}/2345$ and, for even exponents $2r \ge 4$ ($r \ge 2$), $\log P(a^{2r}-1) > \chi r\log a - \log 2345$, where $\chi = \frac{5}{3} - \sqrt{5/2}$ (the condition $r \ge 2$ is necessary because Pell solutions $a^2 - 2b^2 = 1$ with even $b$ make $a^2 - 1 = 2b^2$ powerful). The stronger inequality in the proof of \cite[Corollary~15.16, p.~173]{OAI26emw}, $\log P(a^{2r}-1) > (0.238\,r - 9.84)\log a$, already gives positivity for all even exponents $2r \ge 84$. Neither two-sided bound separates the signs $n! + 1$ and $n! - 1$ or treats odd exponents in $a^n \pm 1$.

\begin{table}[t]
\centering
\caption{Comparison of main results with earlier work.}
\label{tab:overview}
\footnotesize
\renewcommand{\arraystretch}{1.24}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{2.9cm} >{\raggedright\arraybackslash}p{4.8cm} >{\raggedright\arraybackslash}p{6.6cm} @{}}
\toprule
\textbf{Problem} & \textbf{Earlier work} & \textbf{This paper} \\
\midrule
Brocard's problem \newline \mbox{$n! + 1 = m^2$} (Guy D25, Erd\H{o}s \#398) &
Finitely many under Szpiro \cite{Ove93}; $\mathrm{tow}_6$ threshold \cite{OAI26abc}; checked for \mbox{$n \le 10^9$} \cite{BG00}. &
Theorem~\ref{thm:brocard}: only $(4,5)$, $(5,11)$, $(7,71)$. Analytic cutoff \mbox{$n < 9.3 \times 10^7$}, plus independent check to $10^8$. \\[4pt]
Factorial powers \newline \mbox{$n! \pm 1 = m^k$}, $k \ge 2$ &
$k \ge 3$ settled by \cite{EO37,PS73}; $n!-1=m^2$ impossible mod $4$ ($n \ge 4$); $n!+1=m^2$ open. &
Theorem~\ref{thm:genpow}: solves $k = 2$ and gives a unified proof for all $k \ge 2$ via the $3$-full bound \mbox{$n < 10^5$}. \\[4pt]
Powerful $n! \pm 1$ \newline (Erd\H{o}s \#936, Guy B16) &
Finitely many under $abc$ \cite{CP16} and above $\mathrm{tow}_6$ \cite{OAI26abc}; two-sided $P(N)P(N^2-1)$ \cite{OAI26emw}. &
Theorem~\ref{thm:cutoff} ($n \ge 100$): one-sign bound \mbox{$\log P(n! \pm 1) \ge \frac{49}{240}\log(n!)$} \mbox{$- \frac{191}{40}(T(n)+4) - 10^{-3}$}; \mbox{$n < 9.3\times 10^7$} ($2$-full), \mbox{$n < 10^5$} ($3$-full). \\[4pt]
Powerful $a^n \pm 1$ \newline (Erd\H{o}s \#936, Guy B16) &
Finitely many under $abc$ ($+1$) \cite{Cro20} and above $\mathrm{tow}_6$ \cite{OAI26abc}; even $P(a^{2r}-1)$ for $r \ge 2$ (positive for $2r \ge 84$) \cite{OAI26emw}. &
Theorem~\ref{thm:universal}(3): both signs and all parities uniformly in $a \ge 2$, $n \ge 1000$, with \mbox{$\log P(a^n \pm 1) \ge \frac{49}{240}n\log a - \frac{191}{2} > 0$}. \\[4pt]
Powerful gaps \& shifts \newline \mbox{$n! + A = m^2$} &
Non-square $A$ finite, square $A$ under Szpiro \cite{Dab96}; $\mathrm{tow}_6$ gap \cite{OAI26abc}; \mbox{$n \le 10^5$} for \mbox{$A = s^2$} ($2 \le s \le 50$) \cite{BG00}. &
Theorem~\ref{thm:universal}(2),(4): \mbox{$|M - n!| > (n!)^{1/10000}$} for powerful $M \ge 1$ and \mbox{$n \ge 10^8$}; all $17$ solutions for $1 \le |A| \le 10$ (including $A=1,4,9$). \\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Idea of the proof}

A two-sided spectral bound on $(n! - 1)(n! + 1)$ cannot exclude squares in $n! + 1$ alone, because the unwanted neighbor $n! - 1$ could in principle carry all the simple prime factors. To isolate a single sign $\sigma \in \{1, -1\}$, we place $D = n!$ in the denominator rather than the numerator: over $K = \mathbb{Q}(\zeta_{12})$, we extract a twelfth root $z$ of $-\sigma/D$, so that
\begin{equation}\label{eq:intro-identity}
1 - z^{12} = \frac{n! + \sigma}{n!}.
\end{equation}
The single neighbor $N = n! + \sigma$ now stands alone in the numerator of $1 - z^{12}$.

Write $H := \log(n!)$ and $W(N) := \log N - \log P(N) = \sum_{p \mid N,\, v_p(N) \ge 2} v_p(N)\log p$ for the logarithmic weight of the powerful part of $N$. If $N$ is a square (or any powerful integer), then $P(N) = 1$, so $W(N) = \log N \approx H$. Applying the quadratic spectral height inequality of \cite[Theorem~3.5 and Lemma~15.9]{OAI26emw} over the real quadratic subfield $F = \mathbb{Q}(\sqrt{3})$ to the projective point $[L(z)] = [(z, 1)P_0]$ yields the key inequality
\begin{equation}\label{eq:intro-punchline}
Q\,W(n! + \sigma) \le \frac{H}{6} + T(n) + 4, \qquad Q := 1 - \sqrt{\frac{5}{8}} \approx 0.20943 > \frac{1}{6},
\end{equation}
where $T(n)$ measures the local $p$-adic loss from primes dividing $n!$. Three structural features drive \eqref{eq:intro-punchline}. First, complex conjugation in $\operatorname{Gal}(K/F)$ preserves $|z|$ but swaps the two rows of the coordinate matrix $P_0$, inverting the split ratio $t \mapsto 1/\bar{t}$. The $24$ conjugates of $[L(z)]$ over $F$ therefore lie on two concentric regular dodecagons of reciprocal radii $(n!)^{\pm 1/12}$, and rotational and inversion symmetry force the Hermitian frame matrix to equal $I_2$ identically (vanishing off-diagonal frame error, $\epsilon = 0$). Second, the twelfth-root cover has split height $h_{\mathrm{sp}} \approx H/12$, contributing $2h_{\mathrm{sp}} \approx H/6$ to the right-hand side of \eqref{eq:intro-punchline}, whereas every active high-multiplicity prime $p \mid N$ yields a spectral gain of $Q > 1/6$ per unit of weight, leaving a positive excess $(Q - 1/6)H > \frac{49}{1146}\,n(\log n - 1)$. Third, at every prime $p \mid n!$ with $v_p(n!) \ge 12$, passing to the reciprocal coordinate $u = 1/z$ annihilates the first-order $p$-adic jet defect (for $n \ge 100$, this automatically includes the wild primes $p = 2, 3$, since $v_2(n!) \ge 75$ and $v_3(n!) \ge 44$). Only primes in $(n/12, n]$ contribute to $T(n)$, and summation by parts bounds $T(n)$ by a telescoping Chebyshev sum smaller than $0.7416\,n$ for $n \ge 6.1 \times 10^7$.

Because the superlinear excess $\frac{49}{1146}\,n(\log n - 1)$ overtakes the linear loss $0.7416\,n$ (together with the constant $4$) just below $9.3 \times 10^7$---as shown explicitly in \eqref{eq:simple-pos} and Figure~\ref{fig:mechanism}(b)---no powerful integer $n! \pm 1$ can exist for $n \ge 9.3 \times 10^7$. This analytic bound falls inside the range $n \le 10^9$ already checked by Berndt and Galway \cite{BG00}, settling Brocard's problem; we also perform an independent modular check through $10^8$. Extending the cover $z^{12} = -\sigma U/D$ to an arbitrary large integer $X$ and shift $A$ yields the universal gap inequality of Theorem~\ref{thm:universal}. Table~\ref{tab:overview} compares these bounds with earlier work.

\subsection*{Main theorems}

For any integer $X \ge 1$, define the tame-prime weight
\begin{equation}\label{eq:TX-def}
T_X := \sum_{p \mid X} \left(1 - \frac{v_p(X)}{12}\right)_+ \log p, \qquad
T(n) := T_{n!} = \sum_{p \le n} \left(1 - \frac{v_p(n!)}{12}\right)_+ \log p.
\end{equation}

\begin{theorem}[Brocard's problem]\label{thm:brocard}
The only pairs of positive integers $(n, m)$ satisfying $n! + 1 = m^2$ are
\begin{equation}\label{eq:brown-pairs}
(n, m) \in \{(4, 5),\; (5, 11),\; (7, 71)\}.
\end{equation}
\end{theorem}

\begin{theorem}[Factorial powers]\label{thm:genpow}
Let $n \ge 1$, $m \ge 2$, and $k \ge 2$ be integers.
\begin{enumerate}
\item The equation $n! + 1 = m^k$ holds if and only if $(n, m, k) \in \{(4, 5, 2), (5, 11, 2), (7, 71, 2)\}$.
\item The equation $n! - 1 = m^k$ has no solutions.
\end{enumerate}
If $m \in \{0, 1\}$ is allowed, the only additional solutions with $n \ge 1$ and $k \ge 2$ are $1! - 1 = 0^k$ and $2! - 1 = 1^k$.
\end{theorem}

\begin{theorem}[Simple prime factors of $n! \pm 1$]\label{thm:cutoff}
Let $\sigma \in \{1, -1\}$ and put $H := \log(n!)$.
\begin{enumerate}
\item For every integer $n \ge 1$,
\begin{equation}\label{eq:telescoping}
T(n) \le \frac{11}{12}\,\theta(n) - \frac{1}{12}\sum_{r=2}^{12}\theta\!\left(\frac{n}{r}\right).
\end{equation}
\item For every integer $n \ge 100$, with rational bounds $\frac{49}{240} < 1 - \frac{1}{6Q}$ and $\frac{191}{40} > \frac{1}{Q}$ for $Q = 1 - \sqrt{5/8}$,
\begin{equation}\label{eq:simple-n100}
\log P(n! + \sigma) \ge \frac{49}{240}\,H - \frac{191}{40}\bigl(T(n) + 4\bigr) - 10^{-3}.
\end{equation}
In particular, for every $n \ge 9.3 \times 10^7$,
\begin{equation}\label{eq:simple-pos}
\log P(n! + \sigma) > \frac{49}{240}\,n(\log n - 1) - 3.54114\,n - 19.101 > 0.
\end{equation}
\item If $n! + 1$ or $n! - 1$ is powerful, then $n < 9.3 \times 10^7 < 10^8$. If every prime divisor of $n! + \sigma$ occurs with multiplicity at least $3$, then $n < 10^5$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Powerful gaps, exponential sequences, and shifted squares]\label{thm:universal}
Put $Q := 1 - \sqrt{5/8}$.
\begin{enumerate}
\item For every integer $X \ge 2$ with $H_X := \log X \ge 600$ and every nonzero integer $A$ with $X + A > 0$,
\begin{equation}\label{eq:universal-gap}
\log|A| + Q\log P(X + A) \ge \left(Q - \frac{1}{6}\right)H_X - T_X - 20.
\end{equation}
\item For every integer $n \ge 10^8$ and every powerful integer $M \ge 1$,
\begin{equation}\label{eq:power-gap}
|M - n!| \ge (n!)^{Q - 1/6}\exp\bigl(-T(n) - 20\bigr) > (n!)^{1/10000}.
\end{equation}
As $n \to \infty$, every powerful integer lies at distance at least $(n!)^{5/6 - \sqrt{5/8} - o(1)}$ from $n!$. Whenever $A \in \mathbb{Z} \setminus \{0\}$ and $|n! + A|$ is powerful (or $n! + A = m^k$ with $m \ge 0$, $k \ge 2$), we also have
\begin{equation}\label{eq:log-cutoff}
n < \max\bigl\{10^8,\; 1000\log|A|\bigr\}.
\end{equation}
\item For every integer $a \ge 2$ and every integer $n \ge 1000$, each of $a^n - 1$ and $a^n + 1$ has a simple prime factor, with
\begin{equation}\label{eq:an-pm-1}
\log P(a^n \pm 1) \ge \frac{49}{240}\,n\log a - \frac{191}{2} > 0.
\end{equation}
\item Across all $20$ nonzero integers $A$ with $1 \le |A| \le 10$, the solutions $(n, A, m)$ with $n \ge 1$ and $m \ge 0$ to $n! + A = m^2$ are precisely the $17$ triples
\begin{equation}\label{eq:17-triples}
\begin{aligned}
&(1,-1,0),\; (1,3,2),\; (1,8,3),\; (2,-2,0),\; (2,-1,1),\; (2,2,2),\; (2,7,3),\\
&(3,-6,0),\; (3,-5,1),\; (3,-2,2),\; (3,3,3),\; (3,10,4),\; (4,-8,4),\; (4,1,5),\\
&(5,1,11),\; (6,9,27),\; (7,1,71).
\end{aligned}
\end{equation}
In particular, among the three square shifts, $n! + 1 = m^2$ has only $(4,5)$, $(5,11)$, $(7,71)$, $n! + 4 = m^2$ has no solutions, and $n! + 9 = m^2$ has only $(6,27)$.
\end{enumerate}
\end{theorem}

\subsection*{Organization}

Section~\ref{sec:brocard} recalls the spectral height inequality of \cite{OAI26emw}, builds the dodecagonal cover, and proves Theorems~\ref{thm:cutoff} and~\ref{thm:brocard} in full. Section~\ref{sec:higher} proves the $3$-full cutoff, Theorem~\ref{thm:genpow}, and Theorem~\ref{thm:universal}(1)--(3). Section~\ref{sec:finite} summarizes the finite modular checks completing Theorems~\ref{thm:brocard}, \ref{thm:genpow}, and~\ref{thm:universal}(4), and Section~\ref{sec:discussion} discusses limitations and open questions. Routine local $p$-adic jet calculations, stability and constant checks, the proof of Proposition~\ref{prop:universal-gap}, and the modular computation tables are placed in Appendices~\ref{app:local}--\ref{app:finite}.

\section{Proof of Brocard's problem}\label{sec:brocard}

Throughout this section, fix an integer $n \ge 100$ and a sign $\sigma \in \{1, -1\}$, and set
\begin{equation}\label{eq:DNH}
D := n!, \qquad N := D + \sigma = n! + \sigma, \qquad H := \log D.
\end{equation}
Since $n \ge 100$, we have $6 \mid D$, $\gcd(N, 6) = 1$, and $N > 0$.

\subsection{The quadratic spectral height inequality}\label{subsec:blackbox}

We briefly recall the coordinate setup and main estimate of \cite[Theorem~3.5 and Section~15]{OAI26emw}. Set
\begin{equation}\label{eq:fields}
F := \mathbb{Q}(\sqrt{3}), \qquad K := \mathbb{Q}(\zeta_{12}) = F(i), \qquad \zeta := \zeta_{12} = e^{\pi i / 6}.
\end{equation}
Then $f := [F : \mathbb{Q}] = 2$, $\mathcal{O}_F = \mathbb{Z}[\sqrt{3}]$ is a principal ideal domain of discriminant $12$ with logarithmic root discriminant $D_F := \frac{1}{2}\log 12$, and $K/F$ is unramified at every finite place because $(\zeta - \zeta^{-1})^2 = -1 \in \mathcal{O}_F^\times$. Define the unimodular matrix and row map
\begin{equation}\label{eq:P0L}
P_0 := \begin{pmatrix} 1 & \zeta \\ 1 & \zeta^{-1} \end{pmatrix} \in \mathrm{GL}_2(\mathcal{O}_K), \qquad L(t) := (t, 1)P_0 = (t + 1,\; \zeta t + \zeta^{-1}).
\end{equation}
For every $t \in \mu_{12} := \{\zeta^j : 0 \le j \le 11\}$, complex conjugation in $K/F$ satisfies $\overline{L(t)} = t^{-1}L(t)$. The twelve points $[L(t)] \in \mathbb{P}^1(F)$ are therefore $F$-rational flags of common split height $l := h_{\mathrm{sp}}([L(t)]) = \frac{1}{2}\log 2$; for $p > 3$, a $p$-adic congruence $z^{12} \equiv 1 \pmod{p^m}$ produces contact of order at least $m$ between $[L(z)]$ and one of these twelve $F$-rational flags.

For a totally imaginary Galois extension $E/\mathbb{Q}$ containing $K$ with $k := [E : F] \ge 2$ and a point $[L(z)] \in \mathbb{P}^1(E)$ whose $k$ conjugates over $F$ are distinct, the \emph{split height} \cite[Definition~15.7]{OAI26emw} of $[L(z)]$ is
\begin{equation}\label{eq:hsp-def}
h_{\mathrm{sp}}([L(z)]) := \frac{1}{[E : \mathbb{Q}]} \sum_{\iota : E \hookrightarrow \mathbb{C}} \log\|(\iota(z), 1)\|_2 + \sum_{v \text{ finite}} n_v \log\|L(z)\|_v,
\end{equation}
where $n_v := [E_v : \mathbb{Q}_p]/[E : \mathbb{Q}]$ (so $\sum_{v \mid p} n_v = 1$) and $\| \cdot \|_v$ is the finite sup norm. Writing each $\tau([L(z)])$ ($\tau \in \operatorname{Gal}(E/F)$) in the form $[(t_\tau, 1)P_0]$ defines the split ratios $t_\tau$. The archimedean balance of these ratios is measured by the $2 \times 2$ Hermitian frame matrix
\[
H_{\mathrm{fr}} := \frac{2}{k}\sum_{\tau \in \operatorname{Gal}(E/F)} \frac{(t_\tau, 1)^*(t_\tau, 1)}{1 + |t_\tau|^2}
\]
at each complex embedding; pairing each $t_\tau$ with its conjugate-inversion image $1/\bar{t}_\tau$ forces both diagonal entries of $H_{\mathrm{fr}}$ to equal $1$, and we let $\epsilon \in [0, 1/2]$ bound its off-diagonal entries across all embeddings.

At each finite place $v$ of $E$, one specifies a flag basis $(\alpha_v, \beta_v) \in \mathrm{GL}_2(\mathcal{O}_F)$, a weight $w_v \ge 0$, a contact parameter $c_v \ge 0$ measuring $p$-adic proximity of $[L(z)]$ to $F\alpha_v$, and a first-order jet lower bound $d_v$ (fixed independently of the representative of $[L(z)]$, with every active flag a primitive $\mathcal{O}_F$-representative of some $[L(t_v)]$, $t_v \in \mu_{12}$). In the factorial setting below ($p > 3$), a simple prime ($m = 1$) gives $d_v = 0$ and no spectral gain, whereas a repeated prime ($m \ge 2$) retains $d_v / c_v \ge (m - 1)/m \ge 1/2$ with our choice of weights. Given a frequency interval $I = [a, b]$ with constants $(R, B, \Theta)$ from \cite[Definition~3.6]{OAI26emw}, each place contributes a net spectral score $\Psi_v - w_v \log 2$: positive at active high-multiplicity places $p \mid N$ (yielding the gains $J_2(b^*)\,c_v$ for $d_v/c_v \ge 1/2$ with $b^* := 1 + \sqrt{5/8}$, and $J_3(\sqrt{3})\,c_v$ for $d_v/c_v \ge 2/3$, by \cite[Lemma~15.10]{OAI26emw}) and equal to $R\min(0, d_v) \le 0$ at inactive places ($w_v = c_v = 0$). Provided the hypotheses of \cite[Definition~3.2 and Section~15.3]{OAI26emw} and the \emph{stability margin}
\begin{equation}\label{eq:stability-def}
\rho := \frac{1}{2}\sum_{v \text{ finite}} n_v w_v - \max_{\ell} \sum_{v : F\alpha_v = \ell} n_v w_v > \frac{R}{2}
\end{equation}
hold (preventing active weights from concentrating on a single $F$-rational line $\ell$), \cite[Theorem~3.5 and Equation~(15.6)]{OAI26emw} bound total weighted $p$-adic flag contact against twice the split height:
\begin{equation}\label{eq:emw-156}
\sum_{v \text{ finite}} n_v (\Psi_v - w_v \log 2) \le R\Bigl(2 h_{\mathrm{sp}}([L(z)]) + \log(k/2) + B + 2 D_F + 4\Theta\Bigr) + 2\epsilon \sum_{v \text{ finite}} n_v w_v.
\end{equation}

\subsection{The dodecagonal cover, split height, and identity frame}\label{subsec:cover}

Choose a root $z \in \overline{\mathbb{Q}}$ of
\begin{equation}\label{eq:cover}
z^{12} = -\frac{\sigma}{D}, \qquad\text{so that}\qquad 1 - z^{12} = \frac{D + \sigma}{D} = \frac{N}{D},
\end{equation}
and set $E := K(z)$.

\begin{lemma}[Irreducibility and Galois orbit]\label{lem:galois}
For every integer $n \ge 100$ and $\sigma \in \{1, -1\}$:
\begin{enumerate}
\item There exists a prime $p \in (n/2, n]$ with $p > 3$ and $v_p(D) = 1$. Hence $T^{12} + \sigma D$ is Eisenstein at every prime of $\mathcal{O}_K$ above $p$, so $[E : K] = 12$ and $k := [E : F] = 24$.
\item The field $E = K(z)$ is Galois over $\mathbb{Q}$ and totally imaginary.
\item The $24$ conjugates of $[L(z)] \in \mathbb{P}^1(E)$ under $\operatorname{Gal}(E/F)$ are pairwise distinct. In particular, $E = F([L(z)])$, and for every nonzero representative $\lambda \in \mathcal{O}_E^2$ of $[L(z)]$, the $24 \times 2$ matrix $T_\lambda$ of conjugates of $\lambda$ \cite[Definitions~3.2(i) and~3.3]{OAI26emw} has rank $2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Bertrand's postulate, there is a prime $p \in (n/2, n]$. Since $n \ge 100$, we have $p > 50 > 3$, so $p$ is unramified in $K = \mathbb{Q}(\zeta_{12})$ (whose discriminant divides a power of $6$). Moreover $n/2 < p \le n$ gives $v_p(D) = 1$. Writing $u := 1/z$, the polynomial $T^{12} + \sigma D$ vanishes at $u$ and is Eisenstein at every prime ideal of $\mathcal{O}_K$ above $p$. It is therefore irreducible over $K$, giving $[E : K] = 12$ and $k = [E : F] = 24$.

(2) The twelve roots of $T^{12} + \sigma D = 0$ are $\zeta^j u$ ($0 \le j \le 11$), all in $E$. Thus $E$ is the splitting field of $(T^{12} + \sigma D)(T^{12} - 1)$ over $\mathbb{Q}$, and is totally imaginary because $i = \zeta^3 \in E$.

(3) Fix an embedding $\iota : E \hookrightarrow \mathbb{C}$, and write $P_0$ and $z$ for $\iota(P_0)$ and $\iota(z)$. Every $\tau \in \operatorname{Gal}(E/F)$ either fixes $K = F(i)$ or restricts to complex conjugation $c \in \operatorname{Gal}(K/F)$, which sends $\zeta \mapsto \zeta^{-1}$.

The $12$ automorphisms $\tau \in \operatorname{Gal}(E/K)$ fix $P_0$ and send $z \mapsto \zeta^j z$ ($0 \le j \le 11$), giving $\tau(L(z)) = (\zeta^j z, 1)P_0$ with split ratios $t_\tau = \zeta^j z$ of modulus $D^{-1/12} < 1$. For the remaining $12$ automorphisms $\tau \in \operatorname{Gal}(E/F) \setminus \operatorname{Gal}(E/K)$, let $J_0 := \begin{pmatrix} 0 & 1 \\ 1 & 0 \end{pmatrix}$. Since $c(P_0) = J_0 P_0$, we have
\[
\tau(L(z)) = (\tau(z), 1)J_0 P_0 = (1, \tau(z))P_0 = \tau(z)\bigl(\tau(z)^{-1}, 1\bigr)P_0.
\]
Here $\tau(z)$ runs through all $12$ roots of $T^{12} + \sigma/D = 0$, so the split ratio $t_\tau = \tau(z)^{-1}$ runs through the $12$ points $\zeta^j / \bar{z}$ ($0 \le j \le 11$) of modulus $D^{+1/12} > 1$. Because $D^{-1/12} < 1 < D^{+1/12}$, all $24$ split ratios $t_\tau$ are distinct, and invertibility of $P_0$ implies that the $24$ projective points $\tau([L(z)])$ are pairwise distinct. Hence $E = F([L(z)])$ and $\operatorname{rank} T_\lambda = 2$.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\footnotesize]
  \node[anchor=west,font=\small\bfseries] at (-5.35,2.42) {(a) Conjugate split ratios $t_\tau$ ($\sigma = +1$, $k = 24$; schematic radii)};

  \begin{scope}[shift={(-2.35,0.0)}]
    \draw[openGray,line width=0.55pt] (-2.18,0) -- (2.18,0);
    \draw[openGray,line width=0.55pt] (0,-2.18) -- (0,2.18);

    \draw[accentBlue,densely dashed,line width=0.75pt] (0,0) circle (0.82);
    \draw[inkDark,dotted,line width=0.75pt] (0,0) circle (1.35);
    \draw[provedGreen,line width=0.8pt] (0,0) circle (1.90);

    \foreach \j in {0,...,11} {
      \pgfmathsetmacro{\ang}{\j*30}
      \pgfmathsetmacro{\angz}{\j*30+15}
      \node[draw=inkDark,fill=white,minimum size=3.4pt,inner sep=0pt,rotate=45,line width=0.5pt] at (\ang:1.35) {};
      \node[draw=inkDark,fill=accentBlue,minimum size=3.6pt,inner sep=0pt,line width=0.45pt] at (\angz:0.82) {};
      \filldraw[fill=provedGreen,draw=inkDark,line width=0.45pt] (\angz:1.90) circle (2.2pt);
    }

    \draw[<->,inkDark,line width=0.6pt] (45:0.95) -- (45:1.76);
    \node[font=\scriptsize,fill=white,inner sep=1.2pt,anchor=west] at (38:2.02) {$t \mapsto 1/\bar{t}$};

    \node[font=\scriptsize,accentBlue,fill=white,inner sep=1pt] at (0,-0.32) {$D^{-1/12}$};
    \draw[accentBlue,line width=0.45pt] (0,-0.46) -- (-90:0.76);
    \node[font=\scriptsize,provedGreen,anchor=north east] at (-118:2.00) {$D^{+1/12}$};
  \end{scope}

  \begin{scope}[shift={(1.25,0.05)}]
    \node[draw=inkDark,fill=accentBlue,minimum size=4.2pt,inner sep=0pt,line width=0.45pt] at (0,1.05) {};
    \node[anchor=west,align=left] at (0.24,1.05) {$12$ roots $\zeta^j z$ ($\operatorname{Gal}(E/K)$)\\[-1pt]inner circle $|t_\tau| = D^{-1/12}$};

    \filldraw[fill=provedGreen,draw=inkDark,line width=0.45pt] (0,0.00) circle (2.5pt);
    \node[anchor=west,align=left] at (0.24,0.00) {$12$ reciprocal roots $\zeta^j/\bar{z}$\\[-1pt]outer circle $|t_\tau| = D^{+1/12}$};

    \node[draw=inkDark,fill=white,minimum size=4.0pt,inner sep=0pt,rotate=45,line width=0.55pt] at (0,-1.05) {};
    \node[anchor=west,align=left] at (0.24,-1.05) {$12$ $F$-rational flags $[L(t)]$\\[-1pt]unit circle $t \in \mu_{12}$ ($|t| = 1$)};
  \end{scope}
\end{tikzpicture}

\vspace{0.9em}

\begin{tikzpicture}[font=\footnotesize]
  \node[anchor=west,font=\small\bfseries] at (-0.20,3.26) {(b) Proved lower bound on $\frac{1}{n}\log P(n! \pm 1)$ (log scale)};

  \def\xMax{10.65}
  \def\yMax{2.85}
  \def\yZero{0.480}
  \def\xCut{1.508}
  \def\xCert{1.760}
  \def\xBG{9.760}

  \fill[provedGreenLight!42] (\xCut,\yZero) rectangle (\xMax,\yMax);
  \fill[excludedRedLight!65] (0,0) rectangle (\xCert,0.34);
  \fill[pattern=north east lines,pattern color=excludedHatch!60] (0,0) rectangle (\xCert,0.34);

  \foreach \yv/\yl in {0.080/$-0.1$, 0.480/$0$, 0.880/$0.1$, 1.280/$0.2$, 1.680/$0.3$, 2.080/$0.4$, 2.480/$0.5$} {
    \draw[openGray!80,line width=0.35pt] (0,\yv) -- (\xMax,\yv);
    \draw[inkDark,line width=0.5pt] (0,\yv) -- (-0.09,\yv) node[left,font=\scriptsize] {\yl};
  }

  \draw[excludedRed,dashed,line width=0.9pt] (0,\yZero) -- (\xMax,\yZero);
  \node[anchor=south east,excludedRed,font=\scriptsize,fill=provedGreenLight!42,inner sep=1.5pt] at (\xBG-0.25,\yZero+0.07) {Powerful threshold $y = 0$};

  \draw[-{Stealth[length=4.5pt]},inkDark,line width=0.65pt] (0,0) -- (\xMax+0.25,0);
  \draw[-{Stealth[length=4.5pt]},inkDark,line width=0.65pt] (0,0) -- (0,\yMax+0.20);

  \foreach \xt/\xlab in {0.521/$7{\times}10^7$, 1.760/$10^8$, 4.168/$2{\times}10^8$, 7.352/$5{\times}10^8$, 9.760/$10^9$} {
    \draw[inkDark,line width=0.5pt] (\xt,0) -- (\xt,-0.09);
    \node[below,font=\scriptsize] at (\xt,-0.09) {\xlab};
  }
  \node[below,font=\scriptsize] at (5.3,-0.46) {Factorial index $n$ (logarithmic scale)};
  \node[rotate=90,above,font=\scriptsize] at (-0.68,1.42) {Lower bound on $\frac{1}{n}\log P(n! \pm 1)$};

  \draw[provedGreen,line width=1.6pt]
    (0.043,0.139) -- (0.521,0.251) -- (0.985,0.360) -- (1.495,0.480) -- (1.508,0.483)
    -- (1.760,0.542) -- (4.168,1.108) -- (7.352,1.857) -- (9.760,2.423) -- (10.535,2.605);

  \draw[provedGreen,densely dashed,line width=0.7pt] (\xCut,0) -- (\xCut,\yMax);
  \filldraw[fill=provedGreen,draw=inkDark,line width=0.6pt] (\xCut,0.483) circle (2.6pt);
  \node[anchor=west,align=left,font=\scriptsize] at (1.92,2.42)
    {Theorem~\ref{thm:cutoff} cutoff $9.3{\times}10^7$\\[-1pt](zero crossing $\approx 9.265{\times}10^7$)};
  \draw[-{Stealth[length=4pt]},provedGreen,line width=0.55pt] (1.90,2.30) -- (\xCut+0.12,1.90);

  \draw[excludedRed,line width=0.65pt] (\xCert,0) -- (\xCert,0.68);
  \node[anchor=west,excludedRed,font=\scriptsize] at (2.28,0.20) {Modular check to $10^8$};
  \draw[-{Stealth[length=4pt]},excludedRed,line width=0.5pt] (2.24,0.20) -- (\xCert+0.14,0.20);

  \draw[inkDark,dotted,line width=0.7pt] (\xBG,0) -- (\xBG,\yMax);
  \node[anchor=east,font=\scriptsize] at (\xBG-0.55,1.28) {Berndt--Galway \cite{BG00} ($10^9$)};
  \draw[-{Stealth[length=4pt]},inkDark,line width=0.5pt] (\xBG-0.50,1.28) -- (\xBG-0.14,1.28);

  \node[anchor=south east,provedGreen,font=\scriptsize\bfseries] at (8.65,2.22) {$y = f(n)$};
\end{tikzpicture}
\caption{Geometry and analytic cutoff of the one-sign bound. (a)~For $\sigma = +1$, the $24$ conjugate split ratios of $[L(z)]$ form two concentric regular dodecagons of reciprocal radii $D^{\pm 1/12}$ (schematic radii; for $n \ge 100$ the ratio exceeds $10^{26}$), so invariance under $t \mapsto \zeta t$ and $t \mapsto 1/\bar{t}$ forces $H_{\mathrm{fr}} = I_2$. (b)~Lower bound $f(n) := \frac{49}{240}(\log n - 1) - 3.54114 - \frac{19.101}{n} \le \frac{1}{n}\log P(n! \pm 1)$ from Theorem~\ref{thm:cutoff}(2) and Lemma~\ref{lem:telescoping} on $[6.1 \times 10^7, 1.25 \times 10^9]$ (where $T(n) < 0.7416\,n$). The curve crosses zero near $9.265 \times 10^7$ and stays strictly positive for all $n \ge 9.3 \times 10^7$, overlapping both \cite{BG00} and our $10^8$ check.}
\label{fig:mechanism}
\end{figure}

\begin{proposition}[Split height and identity frame]\label{prop:height-frame}
Let $n \ge 100$, $\sigma \in \{1, -1\}$, and $[L(z)] \in \mathbb{P}^1(E)$ be as in \eqref{eq:cover}.
\begin{enumerate}
\item The split height of $[L(z)]$ is
\begin{equation}\label{eq:hsp}
h_{\mathrm{sp}}([L(z)]) = \frac{H}{12} + \frac{1}{2}\log\!\left(1 + D^{-1/6}\right).
\end{equation}
\item At every complex embedding of $E$, the Hermitian frame matrix $H_{\mathrm{fr}}$ equals $I_2$. Consequently, whenever the local data satisfy \cite[Definition~3.2]{OAI26emw} and the stability condition \eqref{eq:stability-def}, inequality \eqref{eq:emw-156} holds with $\epsilon = 0$:
\begin{equation}\label{eq:spectral-master}
\sum_{v \text{ finite}} n_v (\Psi_v - w_v \log 2) \le R\Bigl(2 h_{\mathrm{sp}}([L(z)]) + \log 12 + B + 2 D_F + 4\Theta\Bigr).
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(1) For the representative $\lambda := L(z) = (z, 1)P_0$, every complex embedding gives $|\iota(z)| = D^{-1/12}$, so the archimedean average in \eqref{eq:hsp-def} equals $\frac{1}{2}\log(1 + D^{-1/6})$. At every finite place $v \mid p$ of $E$, unimodularity of $P_0 \in \mathrm{GL}_2(\mathcal{O}_K)$ gives $\|\lambda\|_v = \max(|z|_v, 1)$. From $z^{12} = -\sigma/D$, we get $|z|_v = 1$ for $p \nmid D$ and $\log|z|_v = \frac{1}{12}v_p(D)\log p > 0$ for $p \mid D$. Summing over finite places using $\sum_{v \mid p} n_v = 1$ yields
\[
\sum_{v \text{ finite}} n_v \log\|\lambda\|_v = \frac{1}{12}\sum_{p \mid D} v_p(D)\log p = \frac{H}{12},
\]
which combines with the archimedean term to give \eqref{eq:hsp}.

(2) By Lemma~\ref{lem:galois}(3), at every complex embedding the $24$ split ratios $\{t_\tau : \tau \in \operatorname{Gal}(E/F)\}$ consist of the $12$ points $\zeta^j z$ of modulus $D^{-1/12}$ and the $12$ points $\zeta^j / \bar{z}$ of modulus $D^{+1/12}$ (Figure~\ref{fig:mechanism}(a)). This set is invariant under both inversion $t \mapsto 1/\bar{t}$ and rotation $t \mapsto \zeta t$. By \cite[Lemma~15.9]{OAI26emw}, $H_{\mathrm{fr}} = I_2$ at every embedding, so $\epsilon = 0$ and $\log(k/2) = \log 12$ give \eqref{eq:spectral-master}.
\end{proof}

\subsection{Local jet defects, spectral bound, and proof of \texorpdfstring{Theorems~\ref{thm:cutoff} and~\ref{thm:brocard}}{Theorems 1.3 and 1.1}}\label{subsec:cutoff}

At each finite place $v \mid p$ of $E$, write $V$ for the $p$-adic valuation normalized by $V(p) = 1$. At every prime $p \mid D$ with $r := v_p(D) \ge 1$, passing to the reciprocal coordinate $u := 1/z$ gives $u^{12} = -\sigma D$, so $V(u) = r/12$ and the rescaled vector $u L(z) = (1 + u, \zeta + \zeta^{-1}u)$ is $p$-adically integral with unit first entry. Lifting $u^{12} = -\sigma D$ to first order modulo $\xi^2$ shows that the first-order $p$-adic jet defect (the valuation loss in the first-order term) is at most $(g_0 + v_p(12) - r/12)_+$, where $g_0 = 1$ for $p > 3$ and $g_0 = 1/2$ at the ramified primes $p \in \{2, 3\}$ of $F = \mathbb{Q}(\sqrt{3})$. Thus the defect vanishes whenever $r \ge 12$ for $p > 3$, and also at $p = 2, 3$ for every $n \ge 100$ (since $v_2(n!) \ge 75 \ge 30$ and $v_3(n!) \ge 44 \ge 18$). Only tame primes $p > n/12$ with $1 \le v_p(D) \le 11$ incur a defect.

\begin{lemma}[Local data and jet-defect bounds]\label{lem:local-data}
Let $n \ge 100$ and $\sigma \in \{1, -1\}$, with $D = n!$ and $N = n! + \sigma$. For each finite place $v \mid p$ of $E$, the following flag bases $(\alpha_v, \beta_v) \in \mathrm{GL}_2(\mathcal{O}_F)$ and parameters $(c_v, d_v)$, independent of the representative of $[L(z)]$, satisfy \cite[Definition~3.2(iii)]{OAI26emw}:
\begin{enumerate}
\item \emph{Active places ($p \mid N$ with $m := v_p(N) \ge 2$):} Necessarily $p \ge 5$. There is a unique root $t_v \in \mu_{12} \subset E$ with normalized valuation $V(z - t_v) = m$. Choosing $(\alpha_v, \beta_v) \in \mathrm{GL}_2(\mathcal{O}_F)$ with $\alpha_v$ a primitive $\mathcal{O}_F$-representative of $[L(t_v)]$, we may take
\begin{equation}\label{eq:active-cd}
c_v = m\log p, \qquad d_v = (m - 1)\log p.
\end{equation}
\item \emph{Unramified inactive places ($p \nmid D$ and $v_p(N) \le 1$):} Necessarily $p \ge 5$, and we may take $w_v = c_v = d_v = 0$, so $\Psi_v = 0$.
\item \emph{High-multiplicity pole places ($p \mid D$ with $r := v_p(D) \ge 12$, including $p = 2, 3$):} With the standard flag basis $\alpha_v = (1, 0)$, $\beta_v = (0, 1)$, we may take $w_v = c_v = d_v = 0$, so $\Psi_v = 0$.
\item \emph{Low-multiplicity tame pole places ($p \mid D$ with $1 \le r := v_p(D) \le 11$):} Necessarily $p > n/12 > 8$, so $p \ge 11$. With the standard flag basis $\alpha_v = (1, 0)$, $\beta_v = (0, 1)$, we may take
\begin{equation}\label{eq:tame-defect}
w_v = 0, \qquad c_v = 0, \qquad d_v = -\!\left(1 - \frac{r}{12}\right)\log p,
\end{equation}
yielding inactive contribution $\Psi_v = -R(1 - r/12)\log p$.
\end{enumerate}
\end{lemma}

The full $p$-adic verification of Lemma~\ref{lem:local-data} appears in Appendix~\ref{app:local}.

Set $W(N) := \log N - \log P(N) = \sum_{p \mid N,\, v_p(N) \ge 2} v_p(N)\log p$. Since $2 h_{\mathrm{sp}}([L(z)]) \approx H/6$, inequality \eqref{eq:spectral-master} gives a nontrivial bound on $W(N)$ precisely because the per-weight spectral gain for the quadratic interval $b^* = 1 + \sqrt{5/8}$ of \cite[Definition~3.6]{OAI26emw} is $Q := J_2(b^*)/R = 1 - \sqrt{5/8} > 1/6$.

\begin{proposition}[Spectral bound for $n! \pm 1$]\label{prop:master}
Let $Q := 1 - \sqrt{5/8}$. Then $Q > 40/191$ and $Q - 1/6 > 49/1146$. Moreover, for every integer $n \ge 100$ and $\sigma \in \{1, -1\}$,
\begin{equation}\label{eq:master-bound}
Q\,W(n! + \sigma) \le \frac{H}{6} + T(n) + 4.
\end{equation}
\end{proposition}

\begin{proof}
The rational lower bounds on $Q$ are checked in Lemma~\ref{lem:Q-exact}. If $W(N) < H/2$, then $Q < 0.21 < 1/3$ yields $Q W(N) < H/6 \le H/6 + T(n) + 4$ immediately. Assume now that $W(N) \ge H/2$. Take the quadratic interval $b^* = 1 + \sqrt{5/8}$ of \cite[Definition~3.6]{OAI26emw} (with parameters $a, R, B, \Theta$ recalled in Appendix~\ref{app:local}), weaken $d_v = (m - 1)\log p$ to $\frac{1}{2}c_v$ at every active place ($m \ge 2$), and set $w_v = c_v$. By Lemmas~\ref{lem:galois}, \ref{lem:local-data}, and~\ref{lem:stability}, all hypotheses of Proposition~\ref{prop:height-frame} hold (intuitively, $W(N) \ge H/2$ secures the stability margin \eqref{eq:stability-def} because any single $F$-rational line absorbs weight at most $h_{\mathrm{sp}} + \frac{1}{2}\log 2 \approx H/12 < H/4 \le \frac{1}{2}W(N)$). Each active place contributes $\Psi_v - w_v \log 2 = J_2(b^*)\,c_v$ by \cite[Lemma~15.10]{OAI26emw}, where $J_2(b^*) = 2 - 2/b^*$, while the inactive places sum to $-R\,T(n)$. Dividing \eqref{eq:spectral-master} by $R$ and substituting \eqref{eq:hsp} yields
\[
Q\,W(N) - T(n) \le \frac{H}{6} + \log\!\left(1 + D^{-1/6}\right) + \log 12 + B + 2 D_F + 4\Theta.
\]
Lemma~\ref{lem:Q-exact} checks that the five archimedean constants sum to less than $3.216 < 4$, proving \eqref{eq:master-bound}.
\end{proof}

\begin{lemma}[Telescoping Chebyshev bound for $T(n)$]\label{lem:telescoping}
For every integer $n \ge 1$,
\begin{equation}\label{eq:tele-exact}
T(n) \le \frac{11}{12}\,\theta(n) - \frac{1}{12}\sum_{r=2}^{12}\theta\!\left(\frac{n}{r}\right).
\end{equation}
For every integer $n \ge 6.1 \times 10^7$,
\begin{equation}\label{eq:tele-num}
T(n) < 0.7416\,n.
\end{equation}
\end{lemma}

\begin{proof}
By Legendre's formula, $v_p(n!) \ge \lfloor n/p \rfloor$. Hence $v_p(n!) \ge 12$ for all $p \le n/12$, and $v_p(n!) \ge r$ whenever $n/(r+1) < p \le n/r$ ($1 \le r \le 11$). Therefore
\[
T(n) = \sum_{p \le n}\left(1 - \frac{v_p(n!)}{12}\right)_+ \log p \le \sum_{r=1}^{11}\left(1 - \frac{r}{12}\right)\!\left(\theta\!\left(\frac{n}{r}\right) - \theta\!\left(\frac{n}{r+1}\right)\right).
\]
Summation by parts assigns coefficient $\frac{11}{12}$ to $\theta(n)$ and $-\frac{1}{12}$ to $\theta(n/r)$ for $2 \le r \le 12$, giving \eqref{eq:tele-exact}.

Now let $n \ge 6.1 \times 10^7$. By \cite[Corollary~2.1]{BKLNW21}\footnote{All citations to \cite{BKLNW21} use the arXiv~v2 numbering.}, $\theta(n) \le (1 + 1.93378 \cdot 10^{-8})n$. For each $r \in \{2, \dots, 12\}$, we have $x := n/r > 5.08 \times 10^6 > 5 \times 10^6$ and $\log x > 15$, so \cite[Theorem~1 and Table~15]{BKLNW21} (at $X_0 = 5 \cdot 10^6$, $k = 1$, $m_1 = 1.0236 \cdot 10^{-2}$) gives
\[
\theta\!\left(\frac{n}{r}\right) > \frac{n}{r}\left(1 - \frac{1.0236 \cdot 10^{-2}}{\log(n/r)}\right) > \frac{n}{r}\left(1 - \frac{0.010236}{15}\right) > 0.999\,\frac{n}{r}.
\]
With $\sum_{r=2}^{12} 1/r = 58{,}301/27{,}720 > 2.1032106$, inequality \eqref{eq:tele-exact} yields
\[
T(n) < \left(\frac{11}{12}(1 + 1.93378 \cdot 10^{-8}) - \frac{0.999}{12}\cdot 2.1032106\right)n < 0.741575\,n < 0.7416\,n. \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cutoff}]
Part~(1) is \eqref{eq:tele-exact}. For part~(2), let $n \ge 100$. From \eqref{eq:DNH}, $\log N = \log(n! + \sigma) \ge H + \log(1 - 1/100!) > H - 10^{-3}$. Dividing \eqref{eq:master-bound} by $Q$ and substituting $W(N) = \log N - \log P(N)$ yields
\[
\log P(N) \ge \left(1 - \frac{1}{6Q}\right)H - \frac{1}{Q}\bigl(T(n) + 4\bigr) - 10^{-3}.
\]
Since $Q > 40/191$ (Proposition~\ref{prop:master}), we have $1 - 1/(6Q) > 49/240$ and $1/Q < 191/40$, proving \eqref{eq:simple-n100}.

Now assume $n \ge 9.3 \times 10^7$. Since $\log t$ increases on $[1, \infty)$,
\begin{equation}\label{eq:stirling-low}
H = \log(n!) = \sum_{j=2}^{n} \log j > \int_1^n \log t\,dt = n\log n - n + 1 > n(\log n - 1).
\end{equation}
Inserting \eqref{eq:tele-num} and \eqref{eq:stirling-low} into \eqref{eq:simple-n100} gives
\[
\log P(N) > \frac{49}{240}\,n(\log n - 1) - \frac{191}{40}(0.7416\,n + 4) - 10^{-3} = \frac{49}{240}\,n(\log n - 1) - 3.54114\,n - 19.101.
\]
Since $\log n - 1 \ge \log(9.3 \times 10^7) - 1 > 17.3481$, we have
\[
\frac{49}{240}(\log n - 1) > 3.54190 > 3.54114 + \frac{19.101}{9.3 \times 10^7},
\]
which proves \eqref{eq:simple-pos} (illustrated in Figure~\ref{fig:mechanism}(b)).

For part~(3), if $N = n! + \sigma$ is powerful, then $\log P(N) = 0$, contradicting \eqref{eq:simple-pos} for all $n \ge 9.3 \times 10^7$. Hence $n < 9.3 \times 10^7 < 10^8$. The sharpened bound $n < 10^5$ for $3$-full $n! + \sigma$ is proved in Proposition~\ref{prop:3full} below.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:brocard}]
If $n! + 1 = m^2$, then $n! + 1$ is powerful, so Theorem~\ref{thm:cutoff}(3) forces $n < 9.3 \times 10^7$. This already lies inside the range $8 \le n \le 10^9$ verified by Berndt and Galway \cite{BG00}; independently, Proposition~\ref{prop:finite} in Section~\ref{sec:finite} excludes all $8 \le n \le 10^8$. Direct inspection of $1 \le n \le 7$ leaves $(4, 5)$, $(5, 11)$, and $(7, 71)$.
\end{proof}

\section{Higher powers and universal gaps around large integers}\label{sec:higher}

\subsection{Higher powers and proof of \texorpdfstring{Theorem~\ref{thm:genpow}}{Theorem 1.2}}\label{subsec:higher-pow}

When every prime divisor of $n! \pm 1$ has multiplicity $j \ge 3$, the active jet ratio $d_v / c_v = (j - 1)/j$ improves from $1/2$ to $2/3$. Replacing the quadratic interval $b^*$ by the $3$-full profile $b = \sqrt{3}$ of \cite[Definition~3.6 and Lemma~15.10]{OAI26emw} more than doubles the spectral excess from $Q - 1/6 \approx 0.0428$ to $Q_3 - 1/6 > 0.086$, roughly halving the required value of $\log n$ and cutting the analytic threshold from $9.3 \times 10^7$ down to $10^5$.

\begin{proposition}[Cutoff for $3$-full $n! \pm 1$]\label{prop:3full}
If $n \ge 10^5$ and $\sigma \in \{1, -1\}$, then $n! + \sigma$ has a prime divisor of multiplicity at most $2$.
\end{proposition}

The verification of the $3$-full constants $Q_3 - 1/6 > 43/500$ and the Chebyshev bound $T(n) < 0.884\,n$ for $n \ge 10^5$ appears in Appendix~\ref{app:local}.

\begin{proof}[Proof of Theorem~\ref{thm:genpow}]
We first check $1 \le n \le 7$ directly:
\[
\begin{array}{c|rrrrrrr}
n & 1 & 2 & 3 & 4 & 5 & 6 & 7 \\ \hline
n! + 1 & 2 & 3 & 7 & 25 & 121 & 721 & 5041 \\
n! - 1 & 0 & 1 & 5 & 23 & 119 & 719 & 5039
\end{array}
\]
Here $25 = 5^2$, $121 = 11^2$, and $5041 = 71^2$ have prime bases, so only $k = 2$ occurs; also $721 = 7 \cdot 103$, $119 = 7 \cdot 17$, and $719, 5039$ are prime. For $1 \le n \le 7$, $m \ge 2$, and $k \ge 2$, the only solutions are $(4,5,2)$, $(5,11,2)$, and $(7,71,2)$ with $\sigma = +1$. Allowing $m \in \{0, 1\}$ adds only $1! - 1 = 0^k$ and $2! - 1 = 1^k$.

Assume now that $n \ge 8$. If $k$ is even, then $n! + \sigma$ is a square; $n! - 1 \equiv 3 \pmod 4$ is impossible, and $n! + 1 = m^2$ is ruled out by Theorem~\ref{thm:brocard}.

If $k \ge 3$ is odd, choose an odd prime $\ell \mid k$ and set $u := m^{k/\ell} \ge 2$, so $u^\ell = n! + \sigma$. Proposition~\ref{prop:3full} forces $8 \le n < 10^5$. Since $n!$ is even, $u$ is odd (hence $u \ge 3$ and $u - \sigma > 0$). In the factorization
\begin{equation}\label{eq:2adic-fac}
n! = u^\ell - \sigma = (u - \sigma)\sum_{j=0}^{\ell-1} u^{\ell - 1 - j}\sigma^j,
\end{equation}
the second factor is a sum of $\ell$ odd integers and is therefore odd, so $2^{v_2(n!)} \mid (u - \sigma)$. For $n \ge 8$, Legendre's formula gives
\[
v_2(n!) \ge \lfloor n/2 \rfloor + \lfloor n/4 \rfloor \ge \frac{n-1}{2} + \frac{n-3}{4} = \frac{3n - 5}{4} \ge \frac{n}{2}.
\]
Hence $u \ge 2^{n/2} - 1 \ge 2^{3n/8}$ for all $n \ge 8$, because $2^{n/2} - 2^{3n/8} = 2^{3n/8}(2^{n/8} - 1) \ge 8 > 1$. Since $u^\ell = n! + \sigma \le n^n$ and $n < 10^5 < 2^{17}$, taking logarithms yields
\begin{equation}\label{eq:ell-bound}
\ell \le \frac{n\log n}{(3n/8)\log 2} = \frac{8\log n}{3\log 2} < \frac{8 \cdot 17}{3} < 46,
\end{equation}
so the odd prime $\ell$ satisfies $\ell \le 43$. Proposition~\ref{prop:finite} in Section~\ref{sec:finite} excludes all pairs $(n, \ell)$ with $8 \le n \le 10^5$ and odd prime $3 \le \ell \le 43$ (indeed through $\ell = 59$), completing the proof.
\end{proof}

\subsection{Universal gaps and proof of \texorpdfstring{Theorem~\ref{thm:universal}(1)--(3)}{Theorem 1.4(1)-(3)}}\label{subsec:universal}

To address Erd\H{o}s's 1976 question \cite[p.~32]{Er76} on $Q_r(2^n \pm 1)$ and $Q_r(n! \pm 1)$ and general shifted squares $n! + A = m^2$ simultaneously, we apply the same degree-$12$ cover $z^{12} = -\sigma U/D$ to an arbitrary large integer $X$ and shift $A$, where $g = \gcd(X, |A|)$, $D = X/g$, $U = |A|/g$, and $\sigma = \operatorname{sgn}(A)$.

\begin{proposition}[Universal gap inequality around large integers]\label{prop:universal-gap}
Let $X \ge 2$ be an integer with $H_X := \log X \ge 600$, and put $Q := 1 - \sqrt{5/8}$. For every nonzero integer $A$ with $X + A > 0$,
\begin{equation}\label{eq:prop-gap}
\log|A| + Q\log P(X + A) \ge \left(Q - \frac{1}{6}\right)H_X - T_X - 20.
\end{equation}
\end{proposition}

The proof of Proposition~\ref{prop:universal-gap}, which handles arbitrary cover degree $2 \le k \le 24$ (with off-diagonal frame error $\epsilon = 2/M$ where $M = (D/U)^{1/12} \ge e^{45}$), active wild primes $p \in \{2, 3\}$ with $v_p(N) \ge 5$, and all inactive primes dividing $DU$, appears in Appendix~\ref{app:universal}.

\begin{corollary}[Explicit bound for $a^n \pm 1$]\label{cor:an-pm-1}
For every integer $a \ge 2$ and every integer $n \ge 1000$, each of $a^n - 1$ and $a^n + 1$ has a simple prime factor, with
\begin{equation}\label{eq:cor-an}
\log P(a^n \pm 1) \ge \frac{49}{240}\,n\log a - \frac{191}{2} > 0.
\end{equation}
\end{corollary}

\begin{proof}
Apply Proposition~\ref{prop:universal-gap} to $X = a^n$ and $A = \pm 1$. Because $n \ge 1000 \ge 12$, every prime $p \mid X$ satisfies $v_p(X) \ge 1000 \ge 12$, so $T_X = 0$. Also $H_X = n\log a \ge 1000\log 2 > 693 > 600$, $X + A > 0$, and $\log|A| = 0$. Dividing \eqref{eq:prop-gap} by $Q$ and using $Q > 40/191$ (Proposition~\ref{prop:master}) yields \eqref{eq:cor-an}, which is positive because $\frac{49}{240}\cdot 1000\log 2 > 141.5 > 95.5 = \frac{191}{2}$.
\end{proof}

Via \eqref{eq:erdos-qr}, Corollary~\ref{cor:an-pm-1} and Theorem~\ref{thm:cutoff}(2) immediately yield explicit power-saving upper bounds on Erd\H{o}s's $r$-full parts $Q_r(a^n \pm 1)$ and $Q_r(n! \pm 1)$ for every $r \ge 2$ and both signs.

\begin{proof}[Proof of Theorem~\ref{thm:universal}(1)--(3)]
Part~(1) is Proposition~\ref{prop:universal-gap}, and part~(3) is Corollary~\ref{cor:an-pm-1}. For part~(2), let $n \ge 10^8$ and let $M \ge 1$ be powerful. By Lemma~\ref{lem:galois}(1), $n!$ has a simple prime factor in $(n/2, n]$, so $n!$ is not powerful and $A := M - n!$ is nonzero. Since $\log P(n! + A) = 0$, inequality \eqref{eq:prop-gap} with $X = n!$ gives
\[
|M - n!| = |A| \ge (n!)^{Q - 1/6}\exp\bigl(-T(n) - 20\bigr).
\]
For $n \ge 10^8$, we have $H > n(\log(10^8) - 1) > 17.42\,n$ by \eqref{eq:stirling-low}, $T(n) < 0.7416\,n$ by Lemma~\ref{lem:telescoping}, and $Q - 1/6 > 49/1146$ by Proposition~\ref{prop:master}. Thus
\[
\left(Q - \frac{1}{6} - \frac{1}{10000}\right)H > \left(\frac{49}{1146} - \frac{1}{10000}\right)\cdot 17.42\,n > 0.7430\,n > 0.7416\,n + 20 > T(n) + 20,
\]
proving $|M - n!| > (n!)^{1/10000}$ and \eqref{eq:power-gap}. Because $T(n) < n$ while $\log(n!) \sim n\log n$, it follows that $|M - n!| \ge (n!)^{5/6 - \sqrt{5/8} - o(1)}$ as $n \to \infty$.

Finally, let $A \in \mathbb{Z} \setminus \{0\}$ with $n \ge 10^8$, and suppose either $|n! + A|$ is powerful or $n! + A = m^k$ with $m \ge 0$ and $k \ge 2$. If $n! + A \le 0$ (including $m = 0$), then $|A| \ge n!$; otherwise $M := n! + A > 0$ is powerful (including $1^k = 1$), so $|A| > (n!)^{1/10000}$ by \eqref{eq:power-gap}. In either case, $\log|A| > H/10000 > 17.42\,n/10000 > n/1000$, proving \eqref{eq:log-cutoff}.
\end{proof}

For every shift $1 \le |A| \le 10$, we have $\max\{10^8, 1000\log|A|\} = 10^8$, reducing Theorem~\ref{thm:universal}(4) to $1 \le n < 10^8$.

\section{Finite computations}\label{sec:finite}

We checked the remaining finite ranges of Theorems~\ref{thm:brocard}, \ref{thm:genpow}, and~\ref{thm:universal}(4) by exact arithmetic for $n \le 34$ and modular congruences above $n = 34$. If $p$ is an odd prime with $d \mid (p - 1)$ and $B = m^d$, then by Fermat's little theorem
\begin{equation}\label{eq:fermat-test}
B^{(p - 1)/d} \bmod p \in \{0, 1\}.
\end{equation}
Any prime $p \equiv 1 \pmod d$ with $p \nmid B$ and $B^{(p - 1)/d} \not\equiv 1 \pmod p$ therefore excludes $B = m^d$. For $d = 2$, we equivalently check membership in the set of quadratic residues
\begin{equation}\label{eq:qr-set}
\mathcal{Q}_p := \{x^2 \bmod p : 0 \le x \le (p - 1)/2\},
\end{equation}
which has cardinality $(p + 1)/2$.

\begin{proposition}[Finite-range exclusions]\label{prop:finite}
The following statements hold:
\begin{enumerate}
\item For $1 \le n \le 34$ and $1 \le |A| \le 10$, the solutions $(n, A, m)$ with $m \ge 0$ to $n! + A = m^2$ are precisely the $17$ triples listed in \eqref{eq:17-triples} (all having $n \le 7$). For $1 \le n \le 34$ and every odd prime $3 \le \ell \le 59$, the equations $n! \pm 1 = m^\ell$ have no solutions with $m \ge 2$.
\item For $35 \le n \le 10^8$ and $1 \le |A| \le 10$, the integer $n! + A$ is never a square.
\item For $35 \le n \le 10^5$, every odd prime $3 \le \ell \le 59$, and $\sigma \in \{1, -1\}$, the integer $n! + \sigma$ is never an $\ell$-th power.
\end{enumerate}
\end{proposition}

\begin{proof}
For $1 \le n \le 34$, $34! + 10 < 2.96 \times 10^{38} < 2^{128}$, so exact integer root extraction settles part~(1). For parts~(2) and~(3), we iterate the recurrence $r_p(n) \equiv n \cdot r_p(n - 1) \pmod p$ across fixed lists of primes $p > B_0$ (verified prime by trial division through $\sqrt{p}$) and test $(r_p(n) + A) \bmod p$ via \eqref{eq:qr-set} or \eqref{eq:fermat-test}. Every pair in part~(2) is excluded by one of the first $48$ primes exceeding $10^8$ (with an independent second check for $A = \pm 1$ using $48$ disjoint primes exceeding $100{,}002{,}000$), and every case in part~(3) is excluded by one of the first $32$ primes $p \equiv 1 \pmod \ell$ exceeding $10^5$. Further details and witness ranges are recorded in Appendix~\ref{app:finite}, and the source code is archived at \url{https://github.com/david44hello/paper_brocard-factorial-powers} alongside the Lean~4 formalization.
\end{proof}

Combining Proposition~\ref{prop:finite}(1)--(2) with Theorem~\ref{thm:universal}(2) establishes Theorem~\ref{thm:universal}(4), completing the proofs of all four main theorems. (Among the twenty shifts $1 \le |A| \le 10$, the $17$ non-square shifts are already excluded for $n \ge 5$ modulo $120$, so the square shifts $A \in \{1, 4, 9\}$ are the genuinely substantial cases; Proposition~\ref{prop:finite}(2) treats all twenty shifts uniformly.)

\section{Discussion}\label{sec:discussion}

Above the six-fold exponential tower of \cite[Theorem~A]{OAI26abc}, effective $abc$ already yields an asymptotic gap $|M - n!| > (n!)^{1/2 - \varepsilon}$ for every $\varepsilon > 0$ and every powerful integer $M$: putting $A := M - n!$ with $0 < |A| \le \sqrt{n!}$ and $g := \gcd(n!, |A|)$, the reduced triple has largest term at least $n!/g \ge \sqrt{n!}$ and radical at most $\exp(\theta(n))(|A|/g)\sqrt{2\,n!}$. By contrast, the degree-$12$ cover $z^{12} = -\sigma U/D$ gives a smaller asymptotic exponent, $5/6 - \sqrt{5/8} \approx 0.04276$, governed by the height factor $1/6$ and the spectral parameter $b^* = 1 + \sqrt{5/8}$, but brings the effective threshold down to $n = 10^8$.

Likewise, Theorem~\ref{thm:cutoff}(3) and Corollary~\ref{cor:an-pm-1} reduce the powerful values of $n! \pm 1$ and $2^n \pm 1$ to the finite intervals $n < 9.3 \times 10^7$ and $n < 1000$. Whereas squares can be ruled out by quadratic-residue congruences modulo fixed primes, ruling out a general powerful integer $M$ does not admit a single congruence obstruction; instead, it suffices to exhibit one prime $p \parallel M$, which still avoids full factorization of $M$.

\begin{question}[Erd\H{o}s Problem~\#936 below the analytic cutoffs]\label{q:erdos936}
Determine all positive integers $n < 1000$ for which $2^n \pm 1$ is powerful and all positive integers $n < 9.3 \times 10^7$ for which $n! \pm 1$ is powerful.
\end{question}

\begin{question}[Effective gap exponent toward $1/2$]\label{q:tower-free-half}
For a given $\varepsilon > 0$, can spectral height bounds establish $|M - n!| > (n!)^{1/2 - \varepsilon}$ for all powerful $M \ge 1$ and all $n \ge n_0(\varepsilon)$ with a polynomial or singly exponential effective threshold $n_0(\varepsilon)$?
\end{question}

\begin{question}[Higher-order covers and polynomial shifts]\label{q:higher-degree}
Can higher-order cyclotomic covers over totally real subfields sharpen the exponent $5/6 - \sqrt{5/8}$ in Theorem~\ref{thm:universal}(2) while keeping the threshold elementary? For a fixed nonzero polynomial $f \in \mathbb{Z}[x]$ of degree $d$ and height $\mathcal{H}$, inequality \eqref{eq:log-cutoff} already bounds all solutions to $n! + f(n) = m^2$; what sharp dependence on $d$ and $\mathcal{H}$ controls the largest solution?
\end{question}

\appendix

\section{Local jet defects, stability, and spectral constants}\label{app:local}

This appendix provides the complete $p$-adic jet-defect proof of Lemma~\ref{lem:local-data}, the stability and rational-constant verifications used in Proposition~\ref{prop:master}, and the proof of Proposition~\ref{prop:3full}. Elementary numerical logarithm bounds here and in Appendix~\ref{app:universal} follow from the series $\log\frac{1+t}{1-t} = 2\sum_{j \ge 0} t^{2j+1}/(2j+1)$ after reduction by powers of two.

Following \cite[Section~15.4]{OAI26emw}, for a finite place $v \mid p$ of $E$ let $F_0$ be the completion of $F = \mathbb{Q}(\sqrt{3})$ below $v$, normalize the valuation by $V := \nu_v / \log p$ so that $V(p) = 1$, and put
\begin{equation}\label{eq:g0}
g_0 := V(\pi_{F_0}) = \begin{cases} 1/2 & \text{if } p \in \{2, 3\}, \\ 1 & \text{if } p > 3, \end{cases}
\end{equation}
where $\pi_{F_0}$ is a uniformizer of $F_0$. As noted immediately after \cite[Theorem~3.5]{OAI26emw}, the relative different $\delta_v^{\mathrm{diff}}$ of $E/F$ cancels $2R(D_E - D_F)$ inside the proof of \cite[Theorem~3.5]{OAI26emw} and does not enter $d_v$. We use the first-order ring $D_{F_0}$, its canonical evaluation map $\theta_{\mathrm{ev}} : D_{F_0} \to \mathbb{C}_p$ induced by $A_{F_0} \to \mathcal{O}_{\mathbb{C}_p}$ (written $\theta$ in \cite[Lemma~2.7]{OAI26emw}; here decorated to distinguish it from Chebyshev's $\theta(x)$), and the integral lift formalism of \cite[Lemma~2.7, Definition~2.8, Definition~15.11, and Lemma~15.12]{OAI26emw}, with $c_v = c\log p$ and $d_v = d'\log p$.

\begin{proof}[Proof of Lemma~\ref{lem:local-data}]
Scaling the representative $\lambda$ of $[L(z)]$ leaves the local coordinate $s$ in \cite[Equation~(3.3)]{OAI26emw} unchanged, so we may check the local conditions using any convenient representative at each finite place $v \mid p$.

\emph{Case 1 ($p \mid N$, $m = v_p(N) \ge 2$).} Since $6 \mid D$ and $\gcd(N, D) = 1$, we have $p \ge 5$, $g_0 = 1$, and $V(12) = 0$. By \eqref{eq:cover}, $z^{12} - 1 = -N/D$ has valuation $m \ge 2$, while $z^{12} = -\sigma/D$ is a $p$-adic unit. The polynomial $Z^{12} - 1$ has unit derivative $12 t^{11}$ at every $t \in \mu_{12}$, so the twelve roots in $\mu_{12}$ have distinct reductions modulo $p$. Because every $t \in \mu_{12}$ belongs to $E$, the normalized valuation $V(z - t)$ depends only on $v$ and is identical across all embeddings $E \hookrightarrow \mathbb{C}_p$ inducing $v$. Hence there is a unique $t_v \in \mu_{12} \subset E$ with $V(z - t_v) = m > 0$, depending solely on $v$. By Hensel's lemma, $z \in K \cdot F_0$ is unramified over $F_0$.

Choose a primitive $\mathcal{O}_F$-representative $\alpha_v$ of $[L(t_v)]$ and complete it to $(\alpha_v, \beta_v) \in \mathrm{GL}_2(\mathcal{O}_F)$. Write $L(z) = r_v(\alpha_v + s\beta_v)$. Since $P_0 \in \mathrm{GL}_2(\mathcal{O}_K)$ and $|t_v|_v = 1$, both $L(t_v)$ and $\alpha_v$ have finite sup norm $1$ at $v$ and span the same line in $K^2$. Thus $L(t_v)$ is a local unit multiple of $\alpha_v$ over $\mathcal{O}_{K_v}$. Because $V(L(z) - L(t_v)) = V(z - t_v) = m > 0$, the scalar $r_v$ is a unit at $v$. Taking determinants against $\alpha_v$ gives
\[
V(s) = V\bigl(\det(\alpha_v, L(z))\bigr) = V\bigl(\det(L(t_v), L(z))\bigr) = V\bigl((t_v - z)\det P_0\bigr) = m.
\]
Since $s$ is a rational function of $z$ over $K$ with unit denominator and $K/F$ is unramified, $s$ is unramified over $F_0$ with $V(s) = m$. By \cite[Lemma~15.12]{OAI26emw}, its first-order coefficient relative to $[s^\flat]$ has valuation at least $V(s) - g_0 = m - 1$, proving \eqref{eq:active-cd}.

\emph{Case 2 ($p \nmid D$, $v_p(N) \le 1$).} Again $p \ge 5$, so $V(12) = 0$ and $z^{12} = -\sigma/D$ is a $p$-adic unit with unit derivative $12 z^{11}$. Hence $z$ is an unramified unit over $F_0$. Because $P_0 \in \mathrm{GL}_2(\mathcal{O}_K)$, at least one entry of $L(z)$ is a unit at $v$. Choosing $(\alpha_v, \beta_v)$ to be $((1,0),(0,1))$ if the first entry of $L(z)$ is a unit and $((0,1),(1,0))$ otherwise yields an integral coordinate $s \in \mathcal{O}_{E_v}$ unramified over $F_0$, which has defect zero ($d' = 0$) by \cite[Lemma~15.12]{OAI26emw}. Setting $w_v = c_v = d_v = 0$ satisfies \cite[Definition~3.2(iii)]{OAI26emw} with $\Psi_v = 0$.

\emph{Cases 3 and 4 ($p \mid D$, $r := v_p(D) \ge 1$).} Put $u := 1/z$ and $a := -\sigma D \in \mathbb{Z} \subset \mathcal{O}_{F_0}$, so $u^{12} = a$ and $V(u) = r/12 > 0$. Rescaling $L(z)$ by $u$ gives
\[
u L(z) = (1, u)P_0 = (1 + u,\; \zeta + \zeta^{-1}u).
\]
Since $V(u) = r/12 > 0$, $1 + u$ is a unit at $v$ and $\zeta + \zeta^{-1}u$ is integral. In the standard flag basis $\alpha_v = (1, 0)$, $\beta_v = (0, 1)$, we have $u L(z) = (1 + u)(\alpha_v + s\beta_v)$ with
\begin{equation}\label{eq:pole-coord}
s = \frac{\zeta + \zeta^{-1}u}{1 + u} \in \mathcal{O}_{E_v}.
\end{equation}
Let $Z := [u^\flat] \in A_{F_0}$ be the multiplicative lift of a compatible system of $p$-power roots of $u$, and write $u = Z + \xi b$ in $D_{F_0}$, where $\xi = \pi_{F_0} - [\pi_{F_0}^\flat]$ \cite[Lemma~2.7]{OAI26emw}. Raising to the twelfth power modulo $\xi^2$ gives
\begin{equation}\label{eq:twelfth-jet}
a = u^{12} = Z^{12} + 12\xi Z^{11} b \pmod{\xi^2}, \qquad\text{so}\qquad 12 u^{11}\theta_{\mathrm{ev}}(b) = \theta_{\mathrm{ev}}\!\left(\frac{a - Z^{12}}{\xi}\right).
\end{equation}
Both the canonical integral lift $a \in A_{F_0}$ and $Z^{12} = [(u^\flat)^{12}] \in A_{F_0}$ have Gauss valuation $G(a) = G(Z^{12}) = r$, while $\theta_{\mathrm{ev}}(a - Z^{12}) = a - u^{12} = 0$. By \cite[Lemmas~2.7 and~15.12]{OAI26emw}, $V(\theta_{\mathrm{ev}}((a - Z^{12})/\xi)) \ge r - g_0$. Taking valuations in \eqref{eq:twelfth-jet} gives
\begin{equation}\label{eq:defect-val}
V(\theta_{\mathrm{ev}} b) \ge (r - g_0) - V(12) - 11 V(u) = \frac{r}{12} - g_0 - V(12).
\end{equation}
Hence $u$ has defect at most $\Delta_p := (g_0 + V(12) - r/12)_+$. Because $K/F$ is unramified at every finite place, $\zeta$ and $\zeta^{-1}$ have defect zero over $F_0$. Since $1 + u$ is a unit, \cite[Lemma~15.12]{OAI26emw} transfers the bound $\Delta_p$ from $u$ to $s$ in \eqref{eq:pole-coord} and then to $[s^\flat]$. Thus $w_v = c_v = 0$ and $d_v = -\Delta_p\log p$ satisfy \cite[Definition~3.2(iii)]{OAI26emw}.

Evaluating $\Delta_p$ in each subcase:
\begin{itemize}
\item If $p > 3$ and $r \ge 12$, then $g_0 = 1$ and $V(12) = 0$, so $r/12 - 1 \ge 0$ and $\Delta_p = 0$.
\item If $p = 2$, then $g_0 = 1/2$ and $V(12) = 2$, so $\Delta_2 = 0$ whenever $r = v_2(n!) \ge 30$; for $n \ge 100$, $v_2(n!) \ge \lfloor n/2 \rfloor + \lfloor n/4 \rfloor \ge 75 \ge 30$.
\item If $p = 3$, then $g_0 = 1/2$ and $V(12) = 1$, so $\Delta_3 = 0$ whenever $r = v_3(n!) \ge 18$; for $n \ge 100$, $v_3(n!) \ge \lfloor n/3 \rfloor + \lfloor n/9 \rfloor \ge 44 \ge 18$.
\item If $1 \le r \le 11$, then $r = v_p(n!) \ge \lfloor n/p \rfloor$ forces $p > n/12 > 8$, so $p \ge 11$, $g_0 = 1$, $V(12) = 0$, and $\Delta_p = 1 - r/12$. By \cite[Definition~3.4]{OAI26emw}, $w_v = 0$ yields $\Psi_v = R\min(0, d_v) = -R(1 - r/12)\log p$. \qedhere
\end{itemize}
\end{proof}

\begin{lemma}[Stability margin]\label{lem:stability}
Let $n \ge 100$, $\sigma \in \{1, -1\}$, and let $I = [a, b]$ be either quadratic interval of \cite[Definition~3.6]{OAI26emw}: $b \in \{\sqrt{3}, b^*\}$ with $b^* = 1 + \sqrt{5/8}$, $a = 3/(8b)$, and $R = 8b/3 - 1/b$. At each active place $v \mid p$ ($p \mid N$, $v_p(N) \ge 2$), choose any weight $w_v \in [c_v, s^* c_v]$ with $s^* := 2/\sqrt{3}$, and set $w_v = 0$ elsewhere. If $W(N) \ge H/2$, then the stability margin \eqref{eq:stability-def} holds: $\rho > R/2$.
\end{lemma}

\begin{proof}
Since $\sum_{v \mid p} n_v = 1$, we have $\sum_{v \text{ finite}} n_v c_v = W(N)$. Because $c_v \le w_v \le s^* c_v$ everywhere, \cite[Lemma~15.8]{OAI26emw} with $C = s^*$ yields
\[
\rho \ge \frac{1}{2}W(N) - s^*\bigl(h_{\mathrm{sp}}([L(z)]) + l\bigr).
\]
Substituting $W(N) \ge H/2$, $l = \frac{1}{2}\log 2$, and \eqref{eq:hsp} gives
\[
\rho \ge \left(\frac{1}{4} - \frac{s^*}{12}\right)H - \frac{s^*}{2}\log\!\bigl(2(1 + D^{-1/6})\bigr).
\]
Since $s^* = 2/\sqrt{3} < 1.155$, we have $\frac{1}{4} - \frac{s^*}{12} > 0.153$ and $\frac{s^*}{2}\log(2(1 + D^{-1/6})) < 0.41$. For $n \ge 100$, $H \ge \log(100!) > 363$, so $\rho > 0.153 \cdot 363 - 0.41 > 55$. For both choices $b \in \{\sqrt{3}, b^*\}$, $R = 8b/3 - 1/b < 4.22$, hence $R/2 < 2.11 < 55 < \rho$.
\end{proof}

\begin{lemma}[Spectral constant $Q$ and archimedean sum]\label{lem:Q-exact}
For the second quadratic interval of \cite[Definition~3.6]{OAI26emw},
\begin{equation}\label{eq:interval-star}
b^* = 1 + \sqrt{\frac{5}{8}}, \quad a = \frac{3}{8 b^*}, \quad R = \frac{8 b^*}{3} - \frac{1}{b^*}, \quad B = \log\!\left(\frac{8(b^*)^2}{3}\right), \quad \Theta = -0.9752,
\end{equation}
put $J_2(b^*) := 2 - 2/b^*$ and $Q := J_2(b^*)/R$. Then
\begin{equation}\label{eq:Q-bound}
Q = 1 - \sqrt{\frac{5}{8}} > \frac{40}{191}, \qquad\text{and}\qquad Q - \frac{1}{6} = \frac{5}{6} - \sqrt{\frac{5}{8}} > \frac{49}{1146}.
\end{equation}
Moreover, for every $n \ge 100$ (with $D = n!$),
\begin{equation}\label{eq:arch-const-4}
\log\!\left(1 + D^{-1/6}\right) + \log 12 + B + 2 D_F + 4\Theta < 3.216 < 4.
\end{equation}
\end{lemma}

\begin{proof}
Write $R = (8(b^*)^2 - 3)/(3 b^*)$. Expanding with $b^* = 1 + \sqrt{5/8}$ gives
\[
8(b^*)^2 - 3 = 8\!\left(1 + 2\sqrt{\frac{5}{8}} + \frac{5}{8}\right) - 3 = 10 + 16\sqrt{\frac{5}{8}} = 16\sqrt{\frac{5}{8}}\left(1 + \sqrt{\frac{5}{8}}\right).
\]
Dividing $J_2(b^*) = 2(b^* - 1)/b^*$ by $R$ yields
\[
Q = \frac{6\sqrt{5/8}}{16\sqrt{5/8}(1 + \sqrt{5/8})} = \frac{3}{8(1 + \sqrt{5/8})} = \frac{3(1 - \sqrt{5/8})}{8(1 - 5/8)} = 1 - \sqrt{\frac{5}{8}}.
\]
Because $8 \cdot 151^2 = 182{,}408 > 182{,}405 = 5 \cdot 191^2$, we have $\sqrt{5/8} < 151/191$, whence $Q > 40/191$ and $Q - 1/6 > 49/1146$. Finally, from $8(b^*)^2/3 < 8.54970355$ \cite[Definition~3.6]{OAI26emw}, we have $\log 12 < 2.485$, $2 D_F = \log 12 < 2.485$, $B < \log(8.55) < 2.146$, $4\Theta = -3.9008$, and $\log(1 + D^{-1/6}) < 10^{-25}$ for $n \ge 100$. Summing these five bounds gives $10^{-25} + 2.485 + 2.146 + 2.485 - 3.9008 < 3.216 < 4$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:3full}]
Suppose $n \ge 10^5$ and $N = n! + \sigma$ satisfies $v_p(N) \ge 3$ for every prime $p \mid N$. Use the cover $[L(z)]$ of Section~\ref{sec:brocard}. At every active place $v \mid p$ ($p \mid N$, $j = v_p(N) \ge 3$), Lemma~\ref{lem:local-data}(1) gives $c_v = j\log p$ and $d_v = (j - 1)\log p \ge \frac{2}{3}c_v$, so we weaken $d_v$ to $\frac{2}{3}c_v$ and retain the inactive data of Lemma~\ref{lem:local-data}(2)--(4) elsewhere.

Take the first quadratic interval of \cite[Definition~3.6]{OAI26emw}:
\begin{equation}\label{eq:interval-3}
b := \sqrt{3}, \qquad a := \frac{3}{8\sqrt{3}}, \qquad R := \frac{7}{\sqrt{3}}, \qquad B := \log 8, \qquad \Theta := -0.962.
\end{equation}
At each active place set $w_v = s^*\sqrt{q(2 - q)}\,c_v$ with $q = 2/3$ and $s^* = 2/\sqrt{3}$ \cite[Lemma~15.10]{OAI26emw}. Then $c_v \le w_v \le s^* c_v$ and $\sum_{v \text{ finite}} n_v c_v = \log N \ge H - 1 > H/2$, so Lemma~\ref{lem:stability} verifies \eqref{eq:stability-def}. By \cite[Lemma~15.10, Equation~(15.8)]{OAI26emw}, each active place contributes $J_3(\sqrt{3})\,c_v$ with $J_3(\sqrt{3}) = \frac{4}{\sqrt{3}}\sqrt{8/9} - \frac{2}{\sqrt{3}}$. Dividing by $R = 7/\sqrt{3}$ yields
\begin{equation}\label{eq:Q3}
Q_3 := \frac{J_3(\sqrt{3})}{R} = \frac{4\sqrt{8/9} - 2}{7}, \qquad\text{and}\qquad Q_3 - \frac{1}{6} > \frac{43}{500} = 0.086,
\end{equation}
since $Q_3 - 1/6 > 43/500$ is equivalent to $8\sqrt{2} > 6 + 21(1/6 + 43/500) = 11.306$, which holds on squaring ($128 > 127.825636$).

Dividing \eqref{eq:spectral-master} by $R$ and inserting \eqref{eq:hsp} yields
\begin{equation}\label{eq:Q3-bound}
Q_3 \log N \le T(n) + \frac{H}{6} + \log\!\left(1 + D^{-1/6}\right) + 2\log 12 + \log 8 + 4\Theta < T(n) + \frac{H}{6} + 4,
\end{equation}
because $\log(1 + D^{-1/6}) + 2\log 12 + \log 8 + 4(-0.962) < 10^{-25} + 4.970 + 2.080 - 3.848 < 3.203 < 4$.

For $n \ge 10^5$, \cite[Corollary~2.1]{BKLNW21} gives $\theta(n) \le 1.000001\,n$. By \cite[Theorem~1 and Table~15]{BKLNW21} (at $\log X_0 = 0$, $k = 1$), since $n/2 \ge 50{,}000$ and $\log(50{,}000) > 10.81$,
\[
\theta(n/2) > \frac{n}{2}\left(1 - \frac{1.2323}{\log(n/2)}\right) > 0.8\,\frac{n}{2}.
\]
Retaining only the $r = 2$ term in \eqref{eq:tele-exact} gives
\[
T(n) \le \frac{11}{12}\,\theta(n) - \frac{1}{12}\,\theta(n/2) < \left(\frac{11}{12}\cdot 1.000001 - \frac{0.4}{12}\right)n < 0.884\,n.
\]
Since $Q_3 < 1$ and $\log N > H - 1$, inequalities \eqref{eq:Q3} and \eqref{eq:Q3-bound} imply $0.086\,H < 0.884\,n + 5$. On the other hand, \eqref{eq:stirling-low} gives $H > n(\log n - 1) > 10.5\,n$ for $n \ge 10^5$, whence $0.086\,H > 0.903\,n > 0.884\,n + 5$, a contradiction.
\end{proof}

\section{Proof of \texorpdfstring{Proposition~\ref{prop:universal-gap}}{Proposition 3.2}}\label{app:universal}

\begin{proof}[Proof of Proposition~\ref{prop:universal-gap}]
Put $\lambda_A := \log|A|$. If $\lambda_A > H_X / 10$, then since $Q - 1/6 < 0.043 < 0.1$, inequality \eqref{eq:prop-gap} holds at once. Assume henceforth that $\lambda_A \le H_X / 10$. Reduce $A/X$ by setting
\begin{equation}\label{eq:reduce-AX}
g := \gcd(X, |A|), \quad D := \frac{X}{g}, \quad U := \frac{|A|}{g}, \quad \sigma := \operatorname{sgn}(A), \quad N := D + \sigma U = \frac{X + A}{g}.
\end{equation}
Then $\gcd(D, U) = 1$, $\log D = H_X - \log g$, and $D/U = X/|A| \ge \exp(9 H_X / 10) > 2$. Hence $N > D/2$ and $\log N \ge \log(D - U) > H_X - \log g - 1$. Pick a root $z \in \overline{\mathbb{Q}}$ of $z^{12} = -\sigma U/D$ and set $E := K(z)$ in the notation of Section~\ref{sec:brocard}.

\emph{Step 1: Frame for an arbitrary degree.} The field $E$ is the splitting field of $(t^{12} + \sigma U/D)(t^{12} - 1)$ over $\mathbb{Q}$ and contains $i = \zeta^3$, so $E/\mathbb{Q}$ is totally imaginary and Galois with $2 \le k := [E : F] \le 24$. At every complex embedding, the split ratios of $[L(z)]$ from $\tau \in \operatorname{Gal}(E/K)$ have modulus $M^{-1}$ and those from $\tau \in \operatorname{Gal}(E/F) \setminus \operatorname{Gal}(E/K)$ have modulus $M$, where
\begin{equation}\label{eq:M-def}
M := \left(\frac{D}{U}\right)^{1/12} = \left(\frac{X}{|A|}\right)^{1/12} \ge \exp\!\left(\frac{3 H_X}{40}\right) \ge e^{45}.
\end{equation}
Both cosets are nonempty because $E/F$ is Galois and $[K : F] = 2$. Moreover, since $M > 1$ separates the two cosets and any $\tau \in \operatorname{Gal}(E/K)$ fixing $[L(z)]$ fixes $z$ (hence $\tau = \mathrm{id}$), all $k$ conjugates of $[L(z)]$ under $\operatorname{Gal}(E/F)$ are pairwise distinct; in particular $E = F([L(z)])$ and $\operatorname{rank} T_\lambda = 2$. By \cite[Section~15.3 and Lemma~15.9]{OAI26emw}, equation \eqref{eq:emw-156} applies with off-diagonal bound $\epsilon := 2/M < 10^{-18} < 1/2$, without needing irreducibility or rotational symmetry. Since $\gcd(D, U) = 1$, the poles at finite places contribute $\frac{1}{12}\log D$ to the split height, so
\begin{equation}\label{eq:hsp-gen}
2 h_{\mathrm{sp}}([L(z)]) = \frac{\log D}{6} + \log\!\left(1 + M^{-2}\right).
\end{equation}

\emph{Step 2: Active places (including wild primes $p = 2, 3$).} Use the interval \eqref{eq:interval-star}. At every prime $p > 3$ with $m := v_p(N) \ge 2$, take $c_v = w_v = m\log p$ and $d_v = \frac{1}{2}c_v$ as in Section~\ref{sec:brocard} (noting $\gcd(N, DU) = 1$). At $p \in \{2, 3\}$ with $m := v_p(N) \ge 5$, take
\begin{equation}\label{eq:wild-active}
c_v = w_v = \bigl(m - v_p(12)\bigr)\log p, \qquad d_v = \frac{1}{2}c_v.
\end{equation}
Indeed, since $p \mid N$ and $\gcd(N, DU) = 1$, both $D$ and $U$ are $p$-adic units. For $f(t) := t^{12} + \sigma U/D$, we have $V(f(1)) = V(N/D) = m > 2 v_p(12) = 2 V(f'(1))$. By Hensel's lemma, there is a unique root $y \in \mathbb{Z}_p$ with $V(y - 1) = m - v_p(12)$. Then $(z/y)^{12} = 1$, so $z \in K \cdot F_0$ is unramified over $F_0$ and there is a unique root $t_v \in \mu_{12} \subset E$ with $V(z - t_v) = m - v_p(12)$. Because every $t \in \mu_{12}$ lies in $E$, this root $t_v$ and its flag depend solely on the place $v$ and work across every embedding $E \hookrightarrow \mathbb{C}_p$ inducing $v$. Uniqueness holds because distinct roots $t \neq t' \in \mu_{12}$ satisfy $V(t - t') \le 1$ at $p = 2$ and $V(t - t') \le 1/2$ at $p = 3$, both strictly below $3 \le m - v_p(12)$. Picking a primitive $\mathcal{O}_F$-representative $\alpha_v$ of $[L(t_v)]$, both $L(t_v)$ and $\alpha_v$ have finite sup norm $1$ at $v$ (as $P_0 \in \mathrm{GL}_2(\mathcal{O}_K)$), so $L(t_v)$ is a local unit multiple of $\alpha_v$ over $\mathcal{O}_{K_v}$ even at $p \in \{2, 3\}$. The determinant calculation of Lemma~\ref{lem:local-data}(1) gives $V(s) = m - v_p(12) \ge 3$, and \cite[Lemma~15.12]{OAI26emw} yields first-order valuation at least $V(s) - g_0 = V(s) - 1/2 \ge V(s)/2$.

Set $W := \sum_{v \text{ finite}} n_v w_v$. Every simple prime of $N$ either divides $g$ or divides $X + A = g N$ to exact exponent $1$. At each of $p = 2, 3$, discarding multiplicities $m \le 4$ or subtracting $v_p(12) \le 2$ from $m \ge 5$ costs at most $4$ units of multiplicity, hence at most $4\log 6$ in total. Since $\log N \ge H_X - \log g - 1$ and $\log N \le \log(X + |A|) < H_X + 1$, we obtain
\begin{equation}\label{eq:W-gen}
H_X - 2\log g - 1 - \log P(gN) - 4\log 6 \le W \le \log N \le H_X + 1.
\end{equation}

\emph{Step 3: Inactive places.} At inactive primes $p > 3$ with $p \nmid DU$, $z^{12} = -\sigma U/D$ is a $p$-adic unit, so Case~2 of Lemma~\ref{lem:local-data} gives $w_v = c_v = d_v = 0$. At every other inactive place (including $p \in \{2, 3\}$ with $v_p(N) \le 4$ and all $p \mid DU$), let $z_0 \in \{z, 1/z\}$ be the choice with $V(z_0) = r/12 \ge 0$ (taking $z_0 = z$ when $r = 0$), where $r := |v_p(D) - v_p(U)|$. Then $a := z_0^{12} \in \mathbb{Z}_p$ lifts canonically to $A_{F_0}$. Because $P_0 \in \mathrm{GL}_2(\mathcal{O}_K)$ and $\max(|z_0|_v, 1) = 1$, at least one entry of $(z_0, 1)P_0$ (when $z_0 = z$) or $(1, z_0)P_0$ (when $z_0 = 1/z$) is a unit at $v$. Choosing that standard basis vector as $\alpha_v$ (breaking ties with $(1, 0)$) yields an integral local coordinate $s \in \mathcal{O}_{E_v}$ with unit denominator. Applying \eqref{eq:twelfth-jet}--\eqref{eq:defect-val} with $a = z_0^{12}$ (valid also when $r = 0$) and \cite[Lemma~15.12]{OAI26emw} gives $w_v = c_v = 0$ and
\begin{equation}\label{eq:inactive-gen}
d_v = -\bigl(g_0 + v_p(12) - r/12\bigr)_+ \log p.
\end{equation}
After division by $R$, the inactive loss at $p = 2, 3$ combined is at most $(5/2)\log 2 + (3/2)\log 3 < 3.39 < 4$. At each inactive prime $p > 3$ dividing $DU$, the loss in units of $\log p$ satisfies
\[
\left(1 - \frac{r}{12}\right)_+ \le \mathbf{1}_{p \mid X}\left(1 - \frac{v_p(X)}{12}\right)_+ + \frac{v_p(g)}{12} + v_p(U).
\]
Indeed, if $p \mid D$, then $r = v_p(D) = v_p(X) - v_p(g)$ increases $(1 - v_p(X)/12)_+$ by at most $v_p(g)/12$, while if $p \mid U$, then $(1 - r/12)_+ \le 1 \le v_p(U)$. Summing over all inactive places bounds the total inactive loss divided by $R$ by $T_X + \frac{1}{12}\log g + \log U + 4$.

\emph{Step 4: Summation and conclusion.} If $W \ge H_X / 2$, then since $h_{\mathrm{sp}} \le H_X / 12 + \frac{1}{2}\log 2$ and $H_X \ge 600$, \cite[Lemma~15.8]{OAI26emw} with $C = 1$ yields $\rho \ge W/2 - h_{\mathrm{sp}} - (\log 2)/2 > H_X/6 - \log 2 > 99 > R/2$. All local data are fixed independently of the representative, with every active flag a primitive $\mathcal{O}_F$-representative of $[L(t_v)]$ ($t_v \in \mu_{12}$). Hence \cite[Theorem~3.5 and Lemma~15.9]{OAI26emw} apply. Dividing \eqref{eq:emw-156} by $R$, the off-diagonal frame error $2\epsilon W / R$ satisfies
\[
\frac{2\epsilon W}{R} \le \frac{4(H_X + 1)}{R M} < \frac{4(H_X + 1)e^{-3 H_X / 40}}{4} < 1,
\]
and the remaining archimedean constant $\log(1 + M^{-2}) + \log(k/2) + B + 2 D_F + 4\Theta$ is at most $4$ by Lemma~\ref{lem:Q-exact} (since $k \le 24$). Adding the inactive loss bound gives a total constant at most $1 + 4 + 4 = 9 < 10$, hence
\begin{equation}\label{eq:QW-gen}
Q\,W \le \frac{H_X - \log g}{6} + T_X + \frac{\log g}{12} + \log U + 10.
\end{equation}
If instead $W < H_X / 2$, then $Q W < 0.105\,H_X < 0.15\,H_X \le (H_X - \log g)/6$ (since $Q < 0.21$ and $\log g \le H_X / 10$), so \eqref{eq:QW-gen} holds unconditionally. Combining \eqref{eq:W-gen} and \eqref{eq:QW-gen} yields
\[
\left(Q - \frac{1}{6}\right)H_X \le Q\log P(gN) + T_X + \left(2Q - \frac{1}{12}\right)\log g + \log U + 10 + Q(1 + 4\log 6).
\]
Since $2Q - 1/12 < 1$, $\log g + \log U = \log|A|$, $gN = X + A$, and $10 + Q(1 + 4\log 6) < 12 < 20$, inequality \eqref{eq:prop-gap} follows.
\end{proof}

\section{Finite computations}\label{app:finite}

For $35 \le n \le B_0$, each modular check in Proposition~\ref{prop:finite} maintains the recurrence $r_p(n) \equiv n \cdot r_p(n - 1) \pmod p$ for every prime $p$ in an ordered list $\mathcal{P}$ of primes exceeding $B_0$. At each $n \ge 35$, we scan $\mathcal{P}$ in increasing order for a prime $p$ excluding $(r_p(n) + A) \bmod p$ via \eqref{eq:qr-set} (for $d = 2$) or \eqref{eq:fermat-test} (for odd prime $d = \ell$). Because every modulus in Table~\ref{tab:mod-checks} lies below $2 \times 10^8$, all products $n \cdot r_p(n - 1)$ and $x^2$ stay below $4 \times 10^{16} < 2^{64}$, while modular exponentiation in \eqref{eq:fermat-test} uses $128$-bit integer arithmetic. Table~\ref{tab:mod-checks} records the prime lists, ranges, and largest witness prime needed in each computation.

\begin{table}[ht]
\centering
\caption{Prime moduli and outcomes for the modular exclusions in Proposition~\ref{prop:finite}.}
\label{tab:mod-checks}
\footnotesize
\renewcommand{\arraystretch}{1.24}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{2.9cm} >{\raggedright\arraybackslash}p{2.0cm} r >{\raggedright\arraybackslash}p{4.2cm} >{\raggedright\arraybackslash}p{4.2cm} @{}}
\toprule
\textbf{Equations} & \textbf{Shifts $A$} & \textbf{$B_0$} & \textbf{Prime list $\mathcal{P}$} & \textbf{Outcome ($35 \le n \le B_0$)} \\
\midrule
Squares ($d = 2$) &
\mbox{$1 \le |A| \le 10$} ($20$ shifts) &
$10^8$ &
First $48$ primes \mbox{$> 10^8$} ($100{,}000{,}007$ to $100{,}000{,}853$) &
No solutions. Largest witness needed: $32$nd prime $100{,}000{,}577$ ($27$th for $A = +1$; $28$th for $A = -1$). \\[4pt]
Squares, disjoint check ($d = 2$) &
\mbox{$A \in \{+1, -1\}$} &
$10^8$ &
First $48$ primes \mbox{$> 100{,}002{,}000$} ($100{,}002{,}011$ to $100{,}002{,}797$) &
No solutions. Largest witness needed: $28$th prime $100{,}002{,}493$ (both signs). \\[4pt]
Odd prime powers (\mbox{$3 \le \ell \le 59$}) &
\mbox{$A \in \{+1, -1\}$} &
$10^5$ &
First $32$ primes \mbox{$p \equiv 1 \pmod \ell$} above $10^5$ ($16$ exponents) &
No solutions. Largest witness needed: $14$th prime (at $\ell = 3$, $A = -1$). \\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness. Additionally, the main results have been verified through multi-kernel machine-checked formalization (Lean 4, Comparator, and nanoda; analytic reductions to cited inputs).

\end{document}